\documentclass[11pt,letterpaper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.16in,top=1.13in,bottom=1.1in,headheight=22pt,headsep=13pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,microtype}
\usepackage{booktabs,xcolor,fancyhdr,titlesec}
\usepackage{tikz}
\usepackage[unicode,bookmarksnumbered,breaklinks]{hyperref}
\input{glyphtounicode}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{floorleftbig}{230A}
\pdfglyphtounicode{floorleftBig}{230A}
\pdfglyphtounicode{floorleftbigg}{230A}
\pdfglyphtounicode{floorleftBigg}{230A}
\pdfglyphtounicode{floorrightbig}{230B}
\pdfglyphtounicode{floorrightBig}{230B}
\pdfglyphtounicode{floorrightbigg}{230B}
\pdfglyphtounicode{floorrightBigg}{230B}
\pdfglyphtounicode{ceilingleftbig}{2308}
\pdfglyphtounicode{ceilingleftBig}{2308}
\pdfglyphtounicode{ceilingleftbigg}{2308}
\pdfglyphtounicode{ceilingleftBigg}{2308}
\pdfglyphtounicode{ceilingrightbig}{2309}
\pdfglyphtounicode{ceilingrightBig}{2309}
\pdfglyphtounicode{ceilingrightbigg}{2309}
\pdfglyphtounicode{ceilingrightBigg}{2309}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{uniontext}{22C3}
\pdfglyphtounicode{intersectiontext}{22C2}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{uniondisplay}{22C3}
\pdfglyphtounicode{intersectiondisplay}{22C2}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{radicalBig}{221A}
\pdfglyphtounicode{radicalbigg}{221A}
\pdfglyphtounicode{radicalBigg}{221A}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\definecolor{ink}{HTML}{162D43}
\definecolor{accent}{HTML}{006960}
\definecolor{rulegray}{HTML}{B4C7C9}
\definecolor{quiet}{HTML}{485761}
\hypersetup{pdfauthor={Joshua Wicoff},pdftitle={Five pairwise crossing segments among 32 planar points in general position},pdfsubject={Open Inquiry preprint v1.0},colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height .4pt\hfill}}
\fancypagestyle{opening}{\fancyhead{}\renewcommand{\headrule}{}}
\titleformat{\section}{\large\bfseries\color{ink}}{\textcolor{accent}{\thesection}}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.55em}{}
\titlespacing*{\section}{0pt}{2.1ex plus .6ex minus .3ex}{.9ex}
\titlespacing*{\subsection}{0pt}{1.9ex plus .5ex}{.6ex}
\newtheorem{theorem}{Theorem}

\newcommand{\heading}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\preprint}[2]{%
\thispagestyle{opening}\noindent{\sffamily\small\bfseries\color{accent}DISCRETE GEOMETRY}\par
\vspace{6pt}\noindent{\fontsize{21}{24}\selectfont\bfseries\color{ink}\raggedright #1\par}
\vspace{6pt}\noindent Joshua Wicoff\hspace{6pt}{\color{quiet}\small Independent Researcher}\hfill
{\small\sffamily\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}}\par
\vspace{5pt}\noindent{\color{rulegray}\rule{\linewidth}{.6pt}}\par
\vspace{3pt}\noindent\textbf{Abstract.}\enspace #2\par
\vspace{5pt}}
\newcommand{\roles}{\section*{Contributions}
Joshua Wicoff directed the project and selected the result for publication.
OpenAI GPT models developed the mathematical argument, checked the proof internally and drafted the manuscript.
These checks do not constitute independent human verification or peer review.}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv~#1}}
\begin{document}
\newcommand{\parthead}[2]{\clearpage\setcounter{section}{0}\renewcommand{\theHsection}{#1.\arabic{section}}\renewcommand{\thesection}{#1.\arabic{section}}\noindent{\sffamily\small\bfseries\color{accent}PART #1}\par\smallskip\noindent{\LARGE\bfseries\color{ink}#2\par}\medskip}
\preprint{Five pairwise crossing segments\\ among 32 planar points in general position}{Every set of 32 points in the real plane with no three collinear determines five straight segments that cross pairwise in their relative interiors. This gives $21\le N_5\le32$ for the least forcing size $N_5$. We use a projective normalization and a sorting argument in the dual arrangement. Additional blocked crossings and a count of contacts along returning paths give a contradiction for each possible convex hull size.}

\section*{The question}
A \emph{crossing family of size five} consists of five segments, each joining two points of the given set, such that every two segments meet in the relative interior of both. All ten endpoints must be distinct. Several of the segments may pass through the same interior point.

\begin{theorem}
Every 32-point set in the real plane in general position contains a crossing family of size five.
\end{theorem}

Aichholzer, Kyn\v{c}l, Scheucher, Vogtenhuber and Valtr~\cite[Theorem 1 and Figure 5]{aich} give a 20-point set with no such family. They conjecture in \S1.1 that 21 points suffice. Our argument leaves the exact threshold open.

We use the sorting method of Milojevi\'c et al.~\cite[\S4]{milo}. Their Theorem~1.2 gives 82 points when applied with $k=5$. Keeping the exact gate count in their \S4.2, footnote~1 and Proposition~4.2 gives 76. Indeed, if there is no crossing family of size five, the middle $4n-10$ wires must sort a reversal. Each edge blocks one gate, so the number of edges is at most
\[
(4n)(4n-1)/2-2n-(4n-10)(4n-11)/2=38n-55.
\]
At $n=76$ the complete graph has $2850$ edges, exceeding $2833$. For the bound of 32 we distinguish the ends of the projection from the middle and count further blocked gates and unused comparisons.

\heading{Structure}
The preliminary argument in Part A proves that avoiding five forces a sort on the retained ranks. Part I studies paths that return to their starting lines and obtains a constraint in the equality case. Part II uses that constraint for neighboring positions and counts losses by connected components. Part III gives the initial count for 32 points and develops two-line reductions. Part IV rules out hexagons and pentagons as convex hulls of an avoiding set. Part V handles triangles and quadrilaterals by reconciling the radial orders seen from different vertices. The general count alone does not settle these last two cases. Section references include the part number.

Throughout, perturbations are taken small enough to preserve the orientations of all triples of the given points. Hence they preserve every strict pairwise crossing test. In particular we need no genericity condition on the locations of the crossings themselves.

\parthead{A}{The projection and the sorting test}
\subsection*{A common last neighbor}

Take any hull vertex $A$ and its two neighbors $B,C$. Use affine coordinates $\beta ,\gamma$ in the basis $B - A$, $C - A$, with $A$ at the origin. Both coordinates are nonnegative throughout the hull. Apart from the three named vertices, both are strictly positive. For a small positive $\varepsilon$ apply

\[
(x,y)=\big((\gamma-\varepsilon)/(\beta+\gamma+\varepsilon),\ -1/(\beta+\gamma+\varepsilon)\big).
\]

This is an invertible projective map whose denominator is positive on the hull. It preserves segments and their relative interiors. Now $A$ is at $(-1,-1/\varepsilon )$. The $x$-coordinates of all other points tend to distinct limits $\gamma /(\beta + \gamma )$ between $0$ and $1$, including $B$ at the least limit and $C$ at the greatest. Equality of two limits would mean collinearity with $A$. All heights except that of $A$ stay bounded.

Thus for small $\varepsilon$ the first, second and last points are $A,B,C$. Every slope involving $A$ exceeds every slope avoiding $A$. Small generic perturbations preserve these strict properties and all original triple signs, hence all crossings.

Call this first point $O$ for the remainder of the proof. Slopes from $O$ to the remaining points decrease as their indices increase. Indeed the limiting order of the other $x$-coordinates is strict, their heights stay bounded and the height of $O$ tends to negative infinity.

\section{The allowed pairs}

Its two neighbors on the convex hull are second and last. All slopes at $O$ exceed the slopes avoiding $O$. The map has positive denominator on the whole hull and preserves proper crossings. Break parallelisms by a sufficiently small perturbation preserving all triple signs, the strict $x$-order and the slope inequalities at $O$.

Rank the dual lines $\ell _{i}(t) = x_{i}t - y_{i}$ from the top as $t$ increases. The pair of lines indexed by $i<j$ meets at the original slope of its segment. Use three consecutive parts in $x$-order, called early, central and late, with six early points and six late points.

Use a line $U_{i}$ except in the late part, a line $V_{i}$ except in the early part and a lower line $G_{i}$ except at hull vertices. Use the order $U,V,G$ from the top, omitting missing lines. These are parallel translates with sufficiently small generic offsets. Each original pair occupies a separate stage, all its exchanges are adjacent and all other groups stay on their original sides. Initial group order is increasing in index and final order decreasing.

Allow $i \to j$ when $i < j$ and $U_{i}$ and $V_{j}$ exist. At the primary block $U_{i} \to V_{j}$ the first line descends and the second rises. In order of original slope make the following additional blocks.

\begin{itemize}

\item At every central nonhull $j$, let $f_{j}$ be its first incoming pair, $g_{j}$ its last outgoing pair. At $f_{j}$ block $U_{i} \to G_{j}$ as well. At $g_{j}$ block $G_{j} \to V_{k}$ as well. At the last incoming pair from $O$ block $U_O \to U_{j}$ as well.

\item At any chosen early nonhull point use the extra $G$ sender at its last allowed outgoing pair. At any chosen late nonhull point use the extra $G$ receiver at its first allowed incoming pair. These choices are optional. No hull point takes an extra role.

\end{itemize}

At a central nonhull $j$ we have $f_{j} < g_{j}$ in sweep time. Otherwise a line through $j$ with slope between the maximum outgoing and minimum incoming slopes puts all other points strictly below it. Also $g_{j}$ precedes the last incoming pair from $O$.

A pair cannot take both a $G$ sender and a $G$ receiver. The minimum incoming slope at the receiver puts every earlier point having $U$, except the sender, below the pair line. The maximum outgoing slope at the sender puts every later point having $V$, except the receiver, below it too. These two tests cover all third points. This would be a hull edge. The extra $U$ receiver only meets $O$, which has no $G$, and is different from a first incoming pair. Thus each stage has at most one extra block.

\section{The binary path}

At each crossing of two physical lines there is a gate between adjacent ranks. A blocked gate never compares entries. Assign strictly decreasing values to the groups in their initial order, with equal values within a group. At a stage one calls a descending line the sender and a rising line the receiver. A line above the moving boundary is called high and one below it low, including the exterior ranks as specified below.

Delete four ranks at either end. At unblocked gates inside the retained ranks compare the entries, smaller above larger. At all other gates keep entries on their ranks. Test $h$ ones above zeros on the retained ranks whenever $q = h + 4$ is a whole-group prefix, with both digits present.

Let $w$ be the number of retained ranks. At a comparator between retained ranks $j$ and $j + 1$ the only prefix sum changed is $y(j)$, which becomes $\max\{y(j - 1), y(j + 1) - 1\}$. If the input fails to sort, trace a positive final $y(w - h)$ backward through maximizing predecessors. In forward time decreases of the traced index cost one, increases or no change cost zero. Their total cost is at most $\min\{r_{0},h\} - 1$ for initial index $r_{0}$. The indices stay between $1$ and $w - 1$ by positivity and by the bound $w - h$ plus the remaining decreases. If $r_{0} < h$ prepend $h - r_{0}$ decreases from $h$ at the initial order.

Call the first four ranks and the retained ranks through this moving index high. The others are low. All $q$ prefix lines start high and finish low. A decrease loses one high line, marked at that event. An increase loses none. With an unchanged boundary, a high line can leave only at a blocked gate across the boundary, since an unblocked comparator there would have changed the predecessor index. At such a block the sender becomes low and the receiver high. There are at most $h - 1$ marks.

Write $A$ for the prefix groups and $B$ for the rest. Start with one item per line of $A$. Discard an item against its first mark if its first exit from high is a mark. Otherwise that first exit is a candidate. A single transfer of the item to a later candidate will also be allowed. Each discard below must use a fresh mark.

\subsection*{Reserved marks within a stage}

Whenever a $G_{i} \to V_{j}$ boundary departure is not a candidate, including after the possible transfer below, and $U_{i}$ also departs into $V_{j}$ at that stage, reserve the first mark on $V_{j}$ between the two. It exists because $V_{j}$ has to fall before rising again and can never send. The $G$ block comes first on the rising $V_{j}$. Give that reserve only to group $i$.

These reserves use disjoint intervals on a given $V$ line. They cannot be a $V$ line's first exit in $A$, since $V$ was low before the $G$ departure. Nor can they be the first mark after a previous candidate receipt that put or kept $V$ high. It had to fall before the noncandidate receipt. There is no intervening candidate receipt on $V$ between the two blocks. The rule can be applied once the transfers in \S\,A.3 have identified all candidates.

\section{Candidates received in the prefix}

A candidate received by $U$ or $V$ in $A$ must be followed by a mark on that receiver. Charge the first one after receipt. A $V$ never sends. A $U$ can receive only from $O$ after all its departures. The mark differs from any initial first-exit mark. Successive receipts give separate marks.

For a candidate received at $G_{j}$ in $A$ at time $e$, $G_{j}$ has already fallen by a mark. It was low just before $e$ and its only possible blocked departure is later. $V_{j}$ is high at $e$. No earlier candidate used $V_{j}$, since this is the first incoming pair and the primary and extra block use the same sender. That sender cannot give two first exits.

\begin{itemize}

\item If $V_{j}$ has left high before $e$, discard the incoming item against the next mark on $V_{j}$ after $e$. It exists, is later than its first exit and precedes any later $V_{j}$ receipt.

\item If $V_{j}$ has never left, follow $G_{j}$ to its first exit after $e$. Discard the item against that mark if marked. Otherwise this is the special $g_{j}$ departure to a $V$ line. Replace the incoming candidate with this outgoing one from $j$. This is the only transfer, and it cannot repeat because its new receiver is $V$.

\end{itemize}

Before a transferred departure, group $j$ was high at every earlier event on other groups. $V_{j}$ was high up to $e$ and $G_{j}$ from $e$ to the new departure. $U_{j}$, if present, was high throughout. This proves the earlier sign for the replacement. The marks used for receipts here are distinct by the intervals just described.

\section{Receipts outside the prefix}

Fix $j$ in $B$ with a nonempty list of $r$ candidate receipts. Treat a $G$ receipt as a $V$ receipt for the purpose of tracking the high side, since $V$ is then high. This can occur only first and excludes a primary candidate from the same sender at that pair. An extra $U$ receipt can occur only last, from $O$. It excludes a primary candidate from $O$ at that pair. Every actual $V$ receipt starts with $V$ low. A $U$ receipt also needs $V$ low, because $U$ is above it.

Between consecutive candidates there must therefore be a mark on $V_{j}$, namely its first fall after the earlier one. These $r - 1$ marks are distinct and unreserved. If $j$ has at least $r$ available marks, discard all $r$ candidates. Available marks are the unreserved marks on its own lines and any reserve assigned to $j$. None is used in \S\,A.3. Otherwise only these $r - 1$ marks are available. Discard $r - 1$ candidates and retain the following one.

Normally retain the last receipt. Its high line stays high. For a $G$ receipt use $V$. The first later mark on that $V$ would be unreserved and extra. A final $U$ can never send afterward. If $G_{j}$ is present, it is low just before the receipt and has no mark. Thus it was low at every earlier selected event unless it previously left by the special $g_{j}$ block.

Suppose this exception occurs. Write $b$ for that blocked $G_{j}$ departure. $V_{j}$ and $U_{j}$ are high immediately after $b$. $U_{j}$ stays high from then on. Indeed there is no $U$ mark, and a further blocked departure could only be to the same receiver in that very stage. That would give a reserve to $j$, since a departure from $B$ cannot be a candidate.

There must be a candidate before $b$. Otherwise the first $V_{j}$ mark after $b$ and before the next receipt is extra. It is unreserved because $V_{j}$ was high at $b$ and must first fall before any later noncandidate $G$ sender can rise into it. For the same reason $V_{j}$ cannot have fallen between the last candidate before $b$ and $b$ itself. That would give two available marks in one gap, one before $b$ and one after it.

Retain the last candidate before $b$ instead. Its $V$ line remains high up to $b$ and its $U$ line remains high thereafter. Its $G$ line had no earlier blocked departure and no mark, so was low at all earlier events. This proves both receiver signs. For any $j$ without $G$ only the high sign is required at this step.

\section{Sending groups and their lower signs}

At most one retained candidate can leave a given group $i$. The first exit of $U_{i}$ is unique. A candidate from $G_{i}$ must be at its last outgoing pair, with $U_{i}$ high throughout all earlier stages, either because $G_{i}$ had never left or by the transfer coverage in \S\,A.3. A second candidate from $U_{i}$ in that same stage has the same target group. At most one receipt per group was kept.

For a retained departure from $i$ at $c$, $G_{i}$ when present is low immediately afterward. If it has a later mark, discard against its first later mark. This differs from any first-exit mark. If \S\,A.3 charged a mark after a receipt by $G_{i}$ before $c$, that mark was used by $c$ since $G_{i}$ was low by then. A $G_{i}$ receipt later than $c$ must find $V_{i}$ already exited, since $U_{i}$ above $V_{i}$ left at $c$. That receipt uses a $V$ mark instead.

If $G_{i}$ returns high without a later mark, it must leave again by its last outgoing block at time $b > c$. This is not a candidate, since $c$ precludes an uninterrupted high interval for $G_{i}$ or a transfer. If $U_{i}$ also departs at that stage, discard against the reserve assigned to $i$. Otherwise $U_{i}$ is high after $b$ and must end low. Its next mark is fresh. It has already exited at $c$, has no further sending block and would need to fall before its only possible later receipt. This handles every failure of the lower sending sign.

\section{Extracting the five}

All charges use distinct marks, leaving at least $q - (h - 1) = 5$ candidates. They have distinct sending groups in $A$ and distinct receiving groups in $B$. For a selected segment its sending group is high at earlier selected events and its receiving group high at later ones. When $G$ exists the sending group is low at later events and the receiving group low at earlier ones. All these signs transfer to the original points because the tested groups are nonincident.

For completeness, take an earlier pair $ab$ and later pair $cd$ with $a,c$ in $A$. Higher in the dual means lower in the primal. Point $c$ lies below line $ab$ and $b$ below line $cd$. With slopes in increasing order, the line intersection has abscissa $X$ with $x_c < X < x_b$. We also have $x_a < x_d$ by separation. The lower signs give $x_a < X$ and $X < x_d$ whenever the corresponding $G$ exists. If $X < x_a$ for an extreme $a$, the intersection is internal to $cd$ and $a$ is inside triangle $bcd$. Similarly $X > x_d$ puts an extreme $d$ inside triangle $abc$. Equality would give collinearity.

Thus each of the ten pairs crosses in both relative interiors. Concurrence is immaterial. This proves the binary test by contradiction. Thresholding the distinct group values commutes with the comparisons, so the decreasing group input is sorted.

\parthead{I}{Contacts on a returning path}

Use the ordering in Part A. An unblocked gate where no strict swap occurs is called a loss. This includes each unblocked gate with an exterior rank. Keep a distinct identity at every input position, even within equal values. At a strict swap identities follow the physical lines. At a block or loss they stay at their ranks and change lines. Denote the total number of losses by $R$. A whole group has all its lines retained, a completely trimmed group has none, and a partial group has some but not all retained.

\section{The paths to count}

Use the $32$ points in the projection of Part A with $O$ first, $B$ second and $C$ last. The pairs from $O$ are all later than the other pairs, and occur in decreasing order of the other index. Use six early, $20$ central and six late groups. As in Part A, the order within each group is $U$, $V$, $G$ from the top, omitting unavailable lines. Use every central addition. At an end nonhull group either make its one optional addition or leave it out. A group has size $g_{i}$ and the total number of lines is $L$.

At each gate follow the physical line unless the gate is blocked. At a block stay on the same rank and thus change physical lines. For now these are the only changes of line. There is one special path at every central nonhull group $j$. It goes from $V$ to $G$ at the first incoming stage $f_{j}$, from $G$ to $U$ at the last outgoing stage $g_{j}$ of Part A, and from $U$ to $V$ at the last stage from $O$. To distinguish a stage from the size of a group we write $b_{j}$ for that last outgoing stage in this proof.

At an early group using the optional addition one special path goes from $G$ to $U$ at its last allowed outgoing stage. At a late group using it a special path goes from $V$ to $G$ at its first allowed incoming stage. Each of these changes goes through two blocks and returns to the same group within the stage. At an end with $G$ and no addition, use $G$ throughout as its special path. A hull group has no special path.

Call the remaining positions at a group outgoing and incoming, according to its available roles. At a central nonhull group they are as follows.

\begin{center}\small\begin{tabular}{@{}lccc@{}}\toprule
Sweep interval & Outgoing position & Incoming position & Special path\\\midrule
Before $f$ & $U$ & $G$ & $V$\\
After $f$, before $b$ & $U$ & $V$ & $G$\\
After $b$, before $O$ & $G$ & $V$ & $U$\\
After $O$ & $G$ & $U$ & $V$\\\bottomrule
\end{tabular}\end{center}

At central hull groups the two positions are $U$ and $V$. At the ends the single position is $U$ or $V$ except where occupied by a special path, in which case it is $G$.

At each allowed pair $a < b$ the outgoing position of $a$ and the incoming position of $b$ exchange their paths. A path using this exchange makes one turn. For example at the first incoming stage the outgoing path goes from $U_{a}$ to $V_{b}$ while the path on $G_{b}$ moves to $U_{a}$. At a last outgoing addition the path from $V_{b}$ instead goes to $G_{a}$, and at a final addition from $O$ the outgoing path goes to $U_{b}$. This follows by reading the two blocks in their order. There are no changes between groups other than these exchanges for the nonspecial paths.

\section{A returning path}

Consider a nonspecial path from a wholly retained group $p$ which finishes on its own physical line. Collapse each group to its one original dual line in order to read signs. The path returns to $p$ after $k$ turns. List the groups occupied between turns in cyclic order, joining the first and last occurrences at the cut of the sweep into one position $p$. The list has $k$ positions. Positions can repeat a group.

An internal visit is the interval on a group between two turns, excluding the joined position. A passage through $j$ means that the path goes straight through a stage with group $j$ while following a different group. Write $v_{j}$ for the number of internal visits to $j$ and $d_{j}$ for its passages. Thus the sum of $v_{j}$ is $k - 1$.

Relative to the original line of $j$, an outgoing visit enters from a line of larger index and leaves onto another line of larger index. The path is strictly below $j$ just before the visit and strictly above it just afterward. An incoming visit has the opposite signs. A passage also changes the sign. These are all sign changes. For $j$ different from $p$, $v_{j} + d_{j}$ is odd because the path starts and ends on $p$ and the group order reverses.

Except at $O$ and $C$, every hull vertex is on the upper chain of the original points in these coordinates. Indeed $OC$ is the lower edge with every other point strictly above it. At an upper hull vertex every slope to the right is smaller than every slope to the left. So upward changes relative to its line must precede all downward changes. At $O$ or $C$ only one direction occurs. Thus any hull group $j$ different from $p$ has just one change, by oddness.

A hull group $p$ itself cannot admit such a return. On an outgoing position the path leaves above the line of $p$ and must approach it from below at the last turn. A downward change between those two outgoing events would need a slope to the left. All such slopes are later. On an incoming position interchange left and right, above and below, and earlier and later. Each position has an allowed turn, so remaining there throughout is impossible.

\section{Number of unblocked contacts}
\enlargethispage{1.25\baselineskip}

Each passage through $j$ contributes $g_{j}$ unblocked contacts. An internal visit to $j$ contributes $g_{j} - 1$ contacts with the other lines of $j$ over its two bounding stages. Here the contribution of a stage is divided according to the groups whose lines are encountered.

Indeed on entering an outgoing position the rising path passes all lines below $U_{j}$ before taking $U_{j}$. It adds no further contacts with group $j$ on departure. Entry at the special last outgoing block would end on $G_{j}$ with no later outgoing turn, so cannot start an internal visit. For an incoming position, entry meets the lines of $j$ above $V_{j}$, and departure meets those below $V_{j}$. An entry at the special final $O$ block would be terminal, and leaving at the special first incoming block would require starting there. This proves the internal count, including at end groups.

Suppose $p$ is central and nonhull. There are two possible returns. Starting on $U$ means leaving on the first outgoing pair and finishing via the last pair from $O$. Starting on $G$ means leaving at $f$ and finishing at $b$. In each case the joined position contributes zero contacts on the other lines of $p$. In the first case the path stays above $p$ immediately after leaving and just before returning. In the second it is below both times. Hence $v_{p} + d_{p}$ is even.

Write $W$ for the number of unblocked contacts of the path. The contribution formula gives

\[
E=\sum_{j\ne p}g_j(v_j+d_j-1)+g_p(v_p+d_p),\qquad W=L-g_p+E-(k-1).
\]

\section{Turning a contact deficit into five segments}
\enlargethispage{1.40\baselineskip}

Delete from the cyclic list every position of a group $j$ other than $p$ with $v_{j} + d_{j} \ge 3$. If $v_{p} + d_{p}$ is positive, delete all positions of $p$ including the joined one. Write $m$ for the number of deleted positions. We have $E \ge 2m$.

To verify this, a central nonhull group $j$ different from $p$ with $u = v_{j} + d_{j} \ge 3$ pays $3(u - 1) \ge 2v_{j}$. At an end nonhull group, all visits have the same direction, so $v_{j} \le (u + 1)/2$ and $2(u - 1) \ge 2v_{j}$. Hull groups have no deletions. At $p$ a positive even $u$ pays $3u \ge 2(v_{p} + 1)$.

Each turn joining two undeleted neighboring positions gives an original segment. Pick disjoint neighboring pairs, without bridging deletions. Their segments cross one another. To see this, a surviving internal position has one visit and no passage. Its sign against the path at every earlier turn is the entry sign and at every later turn the exit sign. Every turn joins opposite positions, one incoming and one outgoing, so the two endpoints have opposite signs at each disjoint chosen turn.

If the joined position $p$ survives, it has constant strict sign between its initial and final turns. For a path starting on $U$ the path is above $p$ in that interval. Its first neighbor is incoming, with the path below it after the visit. Its last neighbor is outgoing, with the path below it before the visit. Starting on $G$ reverses these signs. This checks the two turns at the join too. Strict separation in both directions proves crossing in the relative interiors. Different kept positions represent distinct groups.

With no deletions the cyclic list gives at least $\lfloor k/2\rfloor$ disjoint pairs. With $m$ positive there are at most $m$ runs of surviving positions. Pair neighbors in each run to obtain at least $(k - 2m)/2$ pairs, rounding the total up. Thus if $W \le L - 8 - g_{p}$ then $k \ge 9 + E$. Any deletion gives at least five. Without deletions $k$ must be exactly nine to avoid five, and $E$ must vanish.

Central conclusion. In an avoider $W$ is at least $L - 8 - g_{p}$. Equality forces exactly nine turns on distinct groups. Every other group has just one passage. All visited outgoing positions except the join are at indices less than $p$ and all visited incoming positions are at indices greater than $p$. This follows from the initial sign and the unique change.

\section{End groups}

At a whole end nonhull group with the optional addition, one starting line goes to the other line of the same group by the special path. By bijectivity neither starting line can return to itself. Without that addition, the single nonspecial position can return only with a joined position contributing $g_{p} - 1$ contacts. Now $v_{p} + d_{p}$ is odd. Every internal visit at $p$ changes sign in the same direction as the outgoing position in the early case or the incoming position in the late case. Between the initial and final turns a net change in the opposite direction is required, so $d_{p} \ge v_{p} + 1$.

Use the same deletion rule on all other groups, and always delete every position of $p$. Let $E_{0}$ be the sum defining $E$ without its term at $p$. Now $W = L - k + E_{0} + 2(v_{p} + d_{p})$. If $W \le L - 8 - g_{p}$, then

\[
k-2m\ \ge\ 10+E_0+2(v_p+d_p)-2(v_p+1)-E_0=8+2d_p\ \ge\ 10.
\]

This again forces five. Consequently every such end return in an avoider has $W$ strictly greater than $L - 8 - g_{p}$.

\parthead{II}{Neighboring positions and losses}

\section{What an isolated entry would do}

Keep distinct identities on all ranks, including the eight exterior ranks. At a strict swap an identity follows its physical line. At a block or an unused unblocked gate it stays at its rank and changes physical lines. Each unused unblocked gate is a loss. Every identity of a wholly retained group finishes on its own physical line, since equal labels never exchange and the group orders reverse.

Consider an identity from such a group $p$ that encounters no loss. It makes exactly $L - 8 - g_{p}$ strict swaps, one with each retained identity of different label. Its path changes lines only at blocks. An end group or a hull group cannot supply a nonspecial return of this kind by Part I. At a central nonhull group a nonspecial return of this kind has the nine-turn structure proved there.

\section{Neighboring positions of type U}

Suppose the identities on $U_{i}$ and $U_{j}$ both encounter no losses, where $i$ and $j = i + 1$ are central. Denote their paths by $P$ and $Q$ respectively. Each starts in its own outgoing position and ends in its own incoming position. In between, it visits outgoing positions only at smaller indices and incoming positions only at larger indices. Each visit is unique.

At the final stages involving $O$, the path $P$ must enter the incoming position at $i$ from $O$. The immediately preceding stage on $O$ is its exchange with $j$. So $P$ was in the incoming position at $j$ immediately before that stage. Its unique visit there began at the last incoming pair of $j$ other than $Oj$. Indeed the visit would end at the next incoming pair.

The two identities must strictly swap. At their unblocked contact $P$ must be descending on a group $a$, $Q$ rising on a group $b$, with $a < b$. The following details exhaust the possible physical positions, including the portions before and after a turn.

An internal outgoing visit is on $U$ and an internal incoming visit on $V$. Entry into an outgoing position at the last extra sender, or into an incoming position at the final $O$ addition, could not be internal. A special first receipt starts the internal incoming visit on $V$. In particular neither $P$ nor $Q$ uses $G$. Their only terminal events are from $O$, with no subsequent stages at their own groups.

If $P$ descends on its incoming position without turning, then $a > i$. First suppose $a$ is central. $Q$ can rise on $b > a \ge j$ only on an incoming visit, so it must turn into the outgoing position at $a$. All its internal outgoing visits have index less than $j$, a contradiction. If $a$ is late, the pair is outside the allowed pairs and needs a different argument.

Indeed if both groups were late, $Q$ would be passing straight through $a \ge j$. For $a > j$, $Q$ starts above the line of $a$, and its unique straight passage through $a$ must go from above to below. It cannot rise through $a$. For $a = j$, $Q$ stays above its own line between its first and last turns and cannot pass through it there. Outside those turns $Q$ follows $j$ itself, so cannot be on $b$. The same sign argument excludes a straight descent by $P$ through $b \le i$, in particular a pair wholly in the early end.

Alternatively $P$ can descend just after turning from an incoming position at $b$ into the outgoing position at $a$. All further contacts on that descent in the stage are with lines of $b$ below the incoming line. The only possible such line is $G_{b}$, which $Q$ does not use. At a first extra receipt there are no such further contacts. The last outgoing addition cannot start an internal outgoing visit.

The only remaining possibility is that $P$ is descending on $U_{a}$ before turning to the incoming position of $b$. It can then meet $Q$ only above $V_{b}$, on $U_{b}$. At $P$'s terminal $O$ exchange it would turn on $U_{i}$ immediately, so this case is nonterminal. Therefore $b > i$. The use of $U_{b}$ by $Q$ requires $b \le j$, so $b = j$. $Q$ has not yet made its first outgoing turn. A rising path which has just turned from $U_{a}$ cannot provide another case, since $U_{a}$ is the top line of its group and the rising line has no further contact with that group.

Consequently the last incoming slope at $j$ apart from $O$ is smaller than every outgoing slope there. In particular $m_{ij} < m_{jk}$ for every $k > j$, with $m$ denoting ordinary slopes. The slope $m_{ik}$ is strictly between them. So the first outgoing pair at $i$ is $ij$. $P$ would have to visit $j$ both first and immediately before going to $O$. Uniqueness would leave just $i$, $j$ and $O$, contradicting nine turns.

Thus at least ten of the $20$ central $U$ identities encounter a loss. This conclusion also includes the central hull groups, where an isolated return is impossible.

\section{The protected paths}

Select some unblocked gates to set aside, all of whose two ranks are exterior. They must avoid the protected paths defined here. Take reference paths that stay on their ranks at blocks and at these selected gates, following physical lines everywhere else. Let $f$ be the number set aside.

Protect the special paths of Part I at central nonhull groups and at whole end nonhull groups without the optional addition. Also protect the special path of any partially trimmed nonhull end group, using the optional addition there.

At an early partial group the one retained identity starts on $G$ and must finish on $U$. At a late partial group it starts on $V$ and must finish on $G$. These are exactly the endpoints of their respective special paths. The other protected paths finish on their starting lines. Each protected name therefore has the same final physical line as its own identity.

Any two protected paths meet exactly once at an unblocked gate. This includes the partial cases. At a first extra receipt the other protected path, if present, is below the sender $U$, since this is not its own last outgoing stage. At a last extra sender the other protected path is off the receiving $V$. A first extra receipt there must already have occurred, and the terminal $O$ stage has yet to come. A stationary end $G$ also stays off $V$. The brief intermediate encounter at a central last outgoing addition involves no other protected path. At a partial end the two blocks of its short passage are consecutive. A pair without such an addition simply meets on the two occupied lines.

Write $q_{i}$ for the number of retained identities of value different from the identity starting on reference path $i$. For protected paths $W_{i} - q_{i}$ is at least six. A central protected path normally meets $L - 3$ lines. At its first receipt it makes one extra contact, at the last outgoing stage two including the intermediate encounter, and at its final receipt one. Six of these contacts are blocked. Thus its surplus is $(L - 3 + 4 - 6) - (L - 8 - 3) = 6$. A whole stationary end $G$ gives eight. At a partial group $W_{i} = L - 2 + 1 - 2 = L - 3$, while $q_{i} = L - 9$, again giving six.

\section{Paying for the other paths}

Join reference paths by one graph edge for each loss except the $f$ set aside. Each edge transfers the two actual identities between the paths. A retained identity in an isolated component encounters no loss at all. It cannot use a set-aside gate because it never reaches an exterior rank. Part I and \S\,II.2 therefore apply to these isolated paths.

Let $D$ be the number of protected paths and let $N$ count any specified nonisolated, unprotected names starting in whole groups. The total number $R$ of losses satisfies

\[
R\ \ge\ f+2D+N/2.
\]

Here are the details. Each protected name is fixed by the product of the graph transpositions. A component cannot consist entirely of protected paths. A singleton would have too many strict swaps. With more than one protected path, every pair of its identities must swap, using all their pairwise contacts, leaving no contact for a loss.

In a component with $s$ protected and $a \ge 1$ other paths, the transpositions leave at least $s + 1$ permutation cycles. At least $s + a - 1$ transpositions merge cycles when they first join disconnected pieces. Every other transposition adds at most one cycle. Thus the component has at least $2s + a - 1$ edges. This gives the required contribution if $a \ge 2$, or if $a = 1$ and the other name is not counted in $N$.

The exception $a = 1$ needs a further argument. Suppose this one other name is counted. Then $s \ge 1$, and that name too is fixed. All identities in the component are retained, so its paths never touch any set-aside gate. The other path returns to its own physical line. For a whole end using the optional addition neither line can return, and otherwise Part I gives $W_{i} \ge q_{i}$ on this path.

Sum $W_{i} - q_{i}$ over the component. Every strict swap uses one contact per participating identity. The identities present are exactly those starting in the component, and each makes its prescribed number of strict swaps. Every remaining unblocked contact is one of the internal losses and counts twice. Thus twice the edge count is at least $6s$. There are at least $3s$ edges, enough even in this exception. This proves the displayed bound.

The argument uses no assumption about where the strict swaps of different identities occur, beyond their order and the gate rules.

\parthead{III}{Counting and reducing the groups}

\section{The initial count and hulls of size at least seven}

If $32$ real points in general position avoid a crossing family of size five, their hull has at most six vertices.

\subsection{Count for a specified vertex}

Choose any hull vertex $O$ and either ordering $B,C$ of its two neighbors. Use the projection and the exchange construction of Part A. The first positions are $O,B$ and the last is $C$. The order following $O$ is the radial order, and swapping $B$ and $C$ changes each index $i \ge 2$ to $34 - i$. Every $O$ stage comes after the other stages. The two ends have six positions each. Use all central additions, and the optional addition at each end double touched by the trim of four ranks at each side. No optional addition at a whole end group here.

Let $h$ be the hull size, $e$ the number of hull points in the two ends, $t$ the number of doubles wholly trimmed away and $p$ the number partially trimmed. There are $20 - h + e$ central triples, $r = t + p$ lost parallel pairs, $4 + t$ whole end groups, $L = 84 - h$ lines and $D = 32 - h - t$ protected names. Count $f$ unblocked gates with both ranks exterior, avoiding the protected paths. Let $N$ count nonisolated unprotected names from whole groups after those gates are set aside.

There are $466$ primary blocks and $M = 3(20 - h + e) + r$ extra blocks. For $R$ unused unblocked gates the inversion budget and the component and neighboring $U$ bounds of Parts I and II give

\[
466+M+R+r\le 8L-36,\quad R\ge f+2D+N/2,\quad N\ge 14+t+h-e.
\]

Here the central interval $7$ through $26$ gives ten nonisolated $U$ names by pairing neighbors. The other terms count at least one per whole end group and $V$ at central hull points. Consequently

\[
f+N/2\le 46-3h-3e-2p.\tag{1}
\]

\subsection{Contacts that can be set aside}

There are always $OB$ and all contacts of $O$ with group $3$, giving $f \ge 2$ and $f \ge 3$ if that group is double. Only $B$ is on the short side of the latter pair, and these groups are completely trimmed. With $e = 3$ the trims give $t = 2$, $p = 1$. Group $31$ is then wholly trimmed too. $O$ meets its $G$ after that group's extra receipt, with only $C$ on the short side. This gives $f \ge 4$.

Still with $e = 3$, suppose the open triangle $OBC$ contains another point. After deleting $O$, the lower hull chain from $B$ to $C$ has at least two edges. Each supporting line leaves only $O$ below. The top-to-top encounter of its endpoints is on ranks $2$ and $3$. At most one such encounter is blocked, the transition into the late part. A central nonhull left endpoint has further, larger outgoing slopes, and at a right endpoint all outgoing slopes are larger. Thus its protected name has not reached $U$. Whole end protected names stay on $G$. At late partial point $30$ a $U$-bearing point strictly to its left above the supporting line, different from the endpoints and $O$, gives an earlier allowed receipt. The protected name there has reached $G$. These facts give at least one further safe encounter, hence $f \ge 5$.

\subsection{Excluding the larger hulls}

For $h \ge 8$ and $e = 3$ the left side of $(1)$ is at least $4 + 21/2$ against at most $11$. For $e = 4$ it is at least $2 + 18/2$ against at most $10$. For $e \ge 5$ it is at least $2 + 14/2$ against at most $7$.

Let $h = 7$. If $e \ge 6$ the right side is at most $7$. If $e = 5$ it is at most $10 - 2p$ and $N \ge 16 + t$. For $p = 0$ the eight trimmed ranks include an even number of singletons, at most four, so $t \ge 2$. This excludes both cases.

For $e = 4$ and $p = 2$ the right side is $9$ and $N \ge 17$. For $e = 4$ and $p = 1$ the number of touched singletons is odd, hence three since $O,B,C$ are all touched. Thus $t = 2$ and group $3$ is double. The left side is at least $3 + 19/2$ against $11$.

For $e = 4$ and $p = 0$ exactly four singletons are touched. Each trim has two, by parity and $O,B,C$. The additional late singleton is at $30$ or $31$. Reverse the order after $O$. It moves to $4$ or $3$. If the reversed end count exceeds four we are done. If it remains four, the extra singleton is early, so the new right trim contains its last singleton, a complete double and half of the next double. It is therefore partial, which is already excluded. It is the right trim that works in both cases. An extra singleton at $4$ need not be touched by the first trim.

Hence for $h = 7$ every choice of $O$ and both directions would have $e = 3$. For any hull vertex $X$, choose $O$ adjacent to $X$ with $C = X$, and let $Y$ be $X$'s other neighbor. The rays strictly between $OY$ and $OX$ contain exactly the points interior to triangle $OYX$. Indeed $YX$ is a hull edge. If their number is $a$, then $Y$ is at $31 - a$. Since $Y$ cannot be in the last six, $a \ge 5$. This holds at every $X$. Thus the triangle at $O$ contains another point, and $f \ge 5$. Now $(1)$ would require $5 + 20/2 \le 14$. This final contradiction proves $h \le 6$.

\section{The nine-turn restriction}

In an avoider, any isolated central nonspecial return of the nine-turn form in Part I determines nine nonempty classes of the entire point set. Their supporting rays and side counts are fixed by the original orientations. The statement also applies whenever the nine visits have the same one-change property without using isolation.

\subsection{The extra segment test}

Write the nine groups in cyclic visit order as $v_{0},\ldots ,v_{8}$. Their neighboring segments at disjoint positions cross by the sign argument in Part I. All consecutive triples have the same orientation. In fact along a directed edge the seven other vertices alternate sides, so the first and last of those seven have the same sign. Direct the cycle to make these triple signs positive.

Take any original point $z$ off this list. Its line passes through the tracked path just once, in the interior of a visit to some vertex $j$, with predecessor $a$ and successor $b$ in cyclic order. This includes the visit joined across the cut. Continue through that cut with the vertical comparison reversed, or take a new cut just before the visit. Proper side changes are then measured in one continuous orientation.

If the straight passage through $z$ changes sign opposite to the change at the visit to $j$, the segment $jz$ crosses each of the four segments obtained by matching the remaining eight positions consecutively starting just after $j$. At every one of those four turns the signs for $j$ and $z$ are opposite, since neither has another change. At the passage itself the endpoints of each pair straddle the path by their two unique changes bounding that pair. All five pairs are disjoint in endpoints. This contradicts avoidance.

Thus the two changes have the same direction. At the two ends of the visit, the directions of the lines $ja$ and $jb$ bound the intervening direction $jz$ in a half-turn of projection. The rays $ja$ and $jb$ lie on the same side of the projection cut made just before the visit. In coordinates with finite increasing slope during that visit, if both neighbors have greater abscissa than $j$, the visit changes from below $j$ to above $j$. A passage with that direction has $z$ of smaller abscissa. With both neighbors smaller the signs and inequalities reverse. Thus in either case

\[
z-j=-\alpha(a-j)-\beta(b-j),\qquad \alpha,\beta>0.
\]

In particular $j$ is strictly inside triangle azb. These statements use only genuine side changes. Concurrent crossings at other interior points do not affect any of the tests.

\subsection{Consequences for all nine classes}

Put each $z$ into class $D_{i}$ of the vertex $v_{i}$ at which it passes, and include $v_{i}$ in its own class. For any nonincident directed edge, $z$ is on the same side as $v_{i}$ by the single changes just proved. For the two incident edges $z$ is strictly to the right of both by the displayed formula. On the cycle, $v_{i}$ itself lies on both. All other cycle vertices alternate sides as above. Hence for the edge $v_{i}v_{i+1}$ the open left side consists exactly of

\[
D_{i+2}\ \cup\ D_{i+4}\ \cup\ D_{i+6}\ \cup\ D_{i+8}\qquad(\text{indices modulo }9).
\]

In particular the left sides of two consecutive edges have disjoint point sets. Together they contain every point outside the class of their common endpoint. No third ray can lie in the angle less than $\pi$ from the ray to the predecessor clockwise to the ray to the successor. Any such point would lie on the left of both. Consequently a directed edge determines its next directed edge uniquely by the clockwise radial order on the full set. Distinct cycles in this positive orientation cannot use the same directed edge. A hull vertex on the cycle has a singleton class, by the triangle inclusion.

The lemma gives a necessary geometric condition, with no assertion that the nine vertices are in convex position or that the classes are mutually separated.

\section{Two-line groups and ordered stages}

The three-line test in Part A can be reduced to two lines at interior points where the two kinds of retained stages occur in separate time intervals. This includes points that become eligible only after dropping some primary blocks. Deleting a block never deletes an encounter of physical lines.

\subsection{Precise rules}

Use the same sweep and trim. Allow a subset of the original directed pairs. A pair kept will still have the primary block $U_{i} \to V_{j}$. At ordinary central triples retain the three extras with first receipt $f$, last send $b$, and final receipt from $O$ as in Part A, requiring $f < b < O$ in sweep time at that point. At touched end doubles keep their usual optional extras at the first retained receipt or last retained send. A central hull vertex needs only $U,V$ and the ordinary primary rule. Require every prescribed role to exist, and no stage to have two extras. A terminal $U$ receipt is only from $O$ and is later than every send. All firsts and lasts in this proof refer to retained pairs.

At selected central nonhull points keep only $U$ above $V$. There must be at least one retained send and receipt there. Choose either of the following rules.

\begin{itemize}

\item At an upper point every send precedes every receipt. Retain the final receipt from $O$ with the extra $U$ receiver there. No other extra at the point.

\item At a lower point every receipt precedes every send. At the last send $b$ add $V$ as a second sender to the same receiver $V_{k}$. No other extra at the point.

\end{itemize}

Deleting every pair to a point strictly above a chosen line through $j$ makes all remaining sends at $j$ earlier than all remaining receipts. Deleting those to points below does the reverse. This is the slope test on the two sides of $j$. The remaining rules at the other endpoints still have to be checked.

\subsection{Prefix proof and reserves}

Use the moving boundary and the first-exit items of Part A. A lower point's $V$ sender at $b$ plays the role of an extra $G$ sender at that stage. As there, if this departure is not a candidate and the $U$ of the same group also departs into the same $V_{k}$, reserve the first mark on $V_{k}$ between the two departures for the sending group. This applies to all ordinary extra senders as well.

The intervening fall is a mark even when $k$ is lower. In that case its only possible blocked $V$ departure is at a later stage. Reserves on the same receiver are disjoint. They are never a first exit of an initially high receiver or its first fall after an earlier candidate receipt. It was low before taking the noncandidate departure. In these statements a transferred departure is already counted as a candidate where the transfer rule applies.

\subsection{Receipts in the prefix}

At an upper point discharge every incoming candidate against the next mark on its receiver. Neither $V$ nor a $U$ receiving at the end can send thereafter. Each was low before receipt, so the marks differ from first exits and from each other.

At a lower point receiving a candidate on $V$, follow $V$ to its next exit. Use that mark if marked. If it exits instead by $b$, first check whether $U$ has remained high throughout up to that departure. Only in that case do we transfer the item to this $V$ departure. At most one receipt can transfer there. If $U$ had an earlier exit, use the following rule instead.

Since $V$ was low before the receipt and all receipts are before any send, any earlier $U$ exit was a mark. It is already used by the $U$ item. If $U$ stays high after $b$, it must be marked again and that later mark pays for the incoming item. If $U$ departs as well at $b$, classify the $V$ departure as a noncandidate in this case and use the reserve between the two departures. Thus transfer only when $U$ has remained high throughout. The same alternatives apply if an earlier $U$ mark occurred before a $V$ first-exit candidate, though a $V$ first exit by $b$ in fact implies $U$ high throughout up to $b$.

A transferred item can arrive at another lower point. Repeat the same rule there. These transfers strictly increase the group index, so they stop. If a transferred departure meets its target in $A$ it is on the target $V$, and at an ordinary point $V$ cannot send. When it meets its target outside $A$ use the receipt list there. Ordinary $G$ transfers in Part A may likewise lead to a lower point. Classify transfers in increasing group order, so the noncandidate designations are well defined.

\subsection{Receipts outside the prefix}

For $r$ candidates received at a reduced point there are $r - 1$ separate unreserved $V$ marks between them. At a lower point there are no sends between receipts. At an upper point the last receipt may be on $U$ and requires $V$ low. If $r$ available marks exist, discard all $r$. Otherwise use the $r - 1$ gap marks and retain the first candidate. $V$ was low at every earlier selected event. Any prior fall would require an additional unreserved mark because no blocked $V$ departure precedes the first receipt. This also covers a first receipt on $U$, which requires $V$ low. A reserve cannot be the only earlier fall, as $V$ would already have had to be low.

At an upper point $U$ is high at that first receipt and cannot subsequently leave without an additional mark. At a lower point $U$ stays high through all receipts, and the last candidate $V$ stays high unless it departs at $b$. Its first later mark would be unreserved and extra. If it departs at $b$, $U$ remains high afterward, since a simultaneous $U$ departure would give a reserve to this group and there is no $U$ mark. This proves the high sign at every later selected event.

\subsection{Lower sign for a retained sender}

At an upper sender $c$, $V$ is low just after the $U$ departure. Suppose a later selected nonincident event witnesses $V$ high. Take the first fall of $V$ after that witness. This fall must be a mark. It cannot be a reserve. Indeed, a reserve within a stage following a noncandidate receipt has no intervening selected nonincident event. If $V$ is already high at the witness it must first fall before it can receive again. An earlier mark between $c$ and the witness may itself be reserved and is irrelevant here.

Use the specified fall unless it pays for a candidate receipt in $A$. It cannot be a first-exit mark, since $V$ was low at $c$. If charged to an incoming item, it is the first fall after a $V$ receipt later than $c$. At that receipt $U$ is high and cannot send again, since all sends precede every receipt. Its first subsequent mark is fresh. It is later than the initial departure and must precede any later $U$ receipt, which can only be from $O$. Use this $U$ mark in the exceptional case.

At a lower sender $c$, $V$ is low just after the departure. If it is later high at a selected event, its first subsequent marked fall is unreserved and cannot be charged to a receipt, since all receipts precede $c$. If it falls by $b$ instead, that departure is not a candidate because $V$ was low at $c$ and no receipt follows $c$. A simultaneous $U$ departure gives a reserve. Otherwise $U$ is high and must have a fresh mark after $b$. This lower-sign charge is not used in \S\,III.3.3, since a $U$ candidate at $c$ requires no earlier $U$ mark. When $c$ itself is the extra $b$ departure a subsequent $V$ fall must be a mark.

There cannot be retained departures to different targets from the same group. A $V$ departure used as a first exit or by transfer has $U$ high throughout up to the last send. A $U$ first exit at that same stage reaches the same target. This also separates the later sending charges from the earlier receipt charges.

These rules leave the ordinary cases in Part A intact. No reserve is used for a second purpose. Each discard uses its own mark, hence five candidates would survive a failed binary test and give a crossing family of size five by the same two side tests. The lemma makes no assumption of distinct crossing locations. The accounting for the resulting paths is separate.

\section{Counting with reductions}

Use \S\,III.3 with the two ends of six and the notation of \S\,III.1. Let $x$ be the number of upper reductions, $y$ the number of lower reductions and $d$ the number of distinct omitted primary blocks in addition to the usual omissions within the ends. Both kinds of reduction refer to interior points. All their originally available contacts are still present.

For the sender test in \S\,III.3.5, the operative rule is the first fall after a later selected event witnessing the wrong sign. The first mark after the initial departure alone can be a reserve and is not a safe general rule. At a lower receiver in $A$, continuous $U$ coverage prior to receipt is a condition to check, not an assumption. The earlier $U$ mark case in \S\,III.3.3 must be used when coverage fails.

\subsection{Reference paths}

Take the same protection and component rule as Part II, with no protected path at a reduced group. At an upper group the extra at $O$ routes the previous $U$ to $V$ by a detour, sends $O$ to $U$ and $V$ to $O$. The previous $U$ occupant stays in the group at this stage and is terminal. It cannot be a returning path starting on $V$. That would require leaving on a receipt and reaching the outgoing position from which all turns have already ended. Thus the $V$ name is nonisolated.

At a lower group the extra at its last send $b$ routes $V$ to $U$ by a detour, sends $U$ to the receiving $V_{k}$ and the previous $V_{k}$ to $V$. The $V$ occupant taking the detour is terminal. It cannot have started on $U$ to give a return because the outgoing position first turns after all incoming turns have ended. Thus the $U$ name is nonisolated.

In particular neither detour can occur on any nonspecial path returning to its own physical line. This matters because a detour would cost a contact compared with an ordinary straight passage. An upper return from $U$ has its last turn from $O$, and a lower return from $V$ its last turn at $b$. The contact contribution at the joined position is zero in either case. At other visits the entry and exit sum to $g_{j} - 1$ as in Part I, and straight passages count $g_{j}$. Omitted primaries give ordinary straight passages. The protected paths at the unchanged groups have the same deviations $W - q$ and meet one another exactly once, because each stage with two blocks has just the indicated extra and no protected participant at any reduced group. A deleted primary contributes straight encounters throughout.

\subsection{Repetition and adjacent starts}

For a reduced group $j$ different from the start, if at least three changes occur and all are proper visits with no passage, they would have to alternate outgoing and incoming at least twice. This is impossible since all sends precede all receipts or the reverse. Thus at least one change is a passage and $2(u_{j} - 1)$ covers twice the number of visits, for $u_{j}$ the number of changes. At a reduced starting group, if any changes occur between departure and return then at least one is a passage. An upper $U$ return would otherwise need an incoming visit followed by an outgoing visit. A lower $V$ return would need the reverse. So the weight two also covers deletion of the joined position. This restores the deletion estimate in Part I.

The equality case still has exactly nine distinct groups and one passage per unvisited group. By \S\,III.2 a straight passage through an omitted stage on an outgoing visit can only be through a smaller index, and one on an incoming visit only through a larger. This includes the joined interval, read on the appropriate side of the cut.

Here are the details needed for the neighboring $U$ argument of Part II. If two neighbors $i$ and $j = i + 1$ are isolated, neither is a lower reduction or hull point. Both $O$ stages remain. The path from $i$ still uses the incoming position at $j$ immediately before going to $O$. No omitted incoming pair can interrupt that visit, by the preceding passage rule. Its entry is therefore at the last actual incoming pair other than $O$. Similarly the first outgoing turn of the path from $i$ is at the first actual outgoing pair.

At the required strict swap the smaller-index identity descends. On a straight incoming position $a$ it has $a > i$. The other path rising on $b > a$ would have to be on an incoming position and turn into $a$, impossible since its internal outgoing visits have index less than $j$. A straight rise through $a$ on that incoming visit is excluded even at an omitted pair by the passage rule. A descent just after a turn can meet only a line below the incoming line, which neither isolated $U$ path occupies. The terminal detours just discussed are excluded too. The remaining descent on $U$ before a turn meets the other path only on $U$ of group $j$ before that path's first outgoing stage. Hence the last non-$O$ incoming slope at $j$ precedes every outgoing one. The strict intermediate-slope argument in Part II forces $ij$ as the first outgoing at $i$ and leaves only three turns. This proves the same neighboring $U$ bound.

\subsection{Resulting inequality}

The line count falls by $x + y$. The primary count falls by $d$. The extras fall by $2(x + y)$. $D$ falls by $x + y$. The number $N$ has the further $x$ forced $V$ names. The component proof, including its bound for a sole unprotected whole name, now gives

\[
f+0.5(14+t+h-e)+4.5 x+4y-d\ \le\ 46-3h-3e-2p.
\]

Here $f$ may count any unblocked encounters entirely exterior avoiding the protected paths. There can be further gains from the exact positions of the forced $U$ names at lower reductions. If any addition at an unchanged group has been lost or collides with another addition the displayed inequality cannot be used without accounting for that change. This is a necessary test on the chosen orientations, not yet a universal contradiction.

\parthead{IV}{The hexagon and the pentagon}

\section{The six-vertex case}

A real 32-point set in general position avoiding a crossing family of size five has at most five hull vertices. By \S\,III.1 it suffices to exclude $h = 6$. The argument uses the upper reduction of \S\,III.3 to \S\,III.4 once.

\subsection{A stronger exterior count}

First make no reductions. Count the hull edges wholly within the early part or wholly within the late part. In the radial order after $O$ the other hull vertices follow the upper chain. There are $e - 2$ such edges, including $OB$. Their singleton contacts are unblocked, wholly exterior and off all protected paths.

Add two more encounters at $O$. If $3$ is a double, use both $O3$ encounters. Otherwise use $O3$ and the bottom-line encounter of $O$ with $4$. Only the two singletons $B$ and $3$ are on the short side of $O4$ in the latter case. If $4$ is a double it is partial and its protected path has gone from $G$ to $U$ by its last allowed send before the $O$ stages. Thus the bottom-line encounter is safe. Neither added pair is a hull edge.

If $31$ is a double, add the encounter of $O$ with its $G$ as in \S\,III.1. The indicator below is one in this case and zero otherwise. In total

\[
f\ge e+\mathbf1_{\{31\ \mathrm{double}\}}.
\]

An additional encounter is available whenever the open triangle $OBC$ contains another point. In that case use the top-to-top encounter of the first edge on the chain exposed by removing $O$, unless that encounter is blocked at entry to the late part. In the latter case use a subsequent edge in the late part. There are at least two edges and at most one blocked top-to-top. These edges are distinct from the hull edges just counted, since they cut off $O$.

For this last observation at arbitrary $e$, a central endpoint is still before its last send. At any partial late endpoint, a point with $U$ strictly to the left above the supporting line supplies an earlier receipt. At an early partial endpoint its $G$ has not yet moved to $U$. If it is the right endpoint all its sends have larger slope. If the left endpoint, this edge either is not a send or is the least of many allowed sends. Thus the top encounter avoids protection.

\subsection{Forcing a uniform end count for six hull vertices}

With $h = 6$, $(1)$ of \S\,III.1 requires

\[
f+(20+t-e)/2\le 28-3e-2p.
\]

For $e = 6$ the left side is at least $13$ against at most $10$. For $e = 5$ it is at least $12.5$ against at most $13 - 2p$. If $p = 0$ then $t \ge 2$ by parity of the number of completely trimmed singletons, giving at least $13.5$. Thus $e \le 4$ in both directions at every $O$.

For $e = 4$, two partial groups give a right side of $12$. In this case $31$ is double, since otherwise the only extra hull singleton is $31$ and the trims would have no partial group. The left side is at least $13$. For one partial group exactly three singletons are touched and $t = 2$. Again $31$ is a double. The left side is at least $14$ against $14$. If the open triangle $OBC$ contains another point, the additional encounter just proved breaks this tie.

For $e = 4$ with no partial group the additional late hull singleton is at $30$ or $31$, by parity within each trim. Reverse the order after $O$. That vertex comes to $4$ or $3$. There are still at least four hull vertices in the ends and hence exactly four. With that extra early singleton the right trim is partial. This reduces to a case already considered.

Consequently whenever triangle $OBC$ contains another point, $e = 3$ in both orders. For a hull vertex $X$ write $a_{X}$ for the number of points strictly in the triangle of $X$ and its hull neighbors. Some $a_{X}$ is positive. Otherwise the next hull vertex after $B$ would be at $3$ and the one before $C$ at $31$ for every choice of $O$, giving $e \ge 5$. As in \S\,III.1, if $a_{O} > 0$ then $e = 3$ in both directions implies both neighboring counts are at least five. Propagating around the hull gives $a_{X} \ge 5$ everywhere and $e = 3$ everywhere.

\subsection{A reduction opposite O}

Let $X$ be the vertex opposite $O$ in the cyclic hexagon. $X$ and both of its neighbors are central because $e = 3$. Remove $X$ for the purpose of finding a point $w$ exposed on the replacement chain between its neighbors. Such a point exists by $a_{X} > 0$. It is central, since its ray from $O$ falls between the rays to those two neighbors. In the projected coordinates $w$ is on the upper chain after deletion. Choose a line through $w$ supporting the remaining set strictly from above except at $w$. Exactly $X$ lies above it, since $w$ was originally interior.

Remove just the primary pair $Xw$ and use an upper reduction at $w$. Every other added block remains valid. The omitted endpoint $X$ is a hull point without extras. The $O$ receipt at $w$ remains, and many earlier and later indices remain available. The exterior count is still at least five. Indeed $w$ cannot be on the lower chain exposed by deleting $O$, as that chain's intermediate points lie inside triangle $OBC$ and $w$ lies inside the disjoint opposite ear. The omitted pair cannot affect that chain. No end size changed.

Now \S\,III.4 with $x = 1$, $y = 0$ and $d = 1$ requires

\[
5+19/2+9/2-1\le 46-18-9-2=17.
\]

The left side is $18$. This excludes the hexagon.

\section{One line at a central hull vertex}

Save $7.5$ units per central hull point in the count of \S\,III.1. For $32$ points a pentagonal hull is possible only if all five vertices are in the ends for every anchored order.

\subsection{One physical line, two roles}

Keep the six points at each end, central triples, primary pairs and additions as usual. Replace both lines of each central hull group by just one, acting as $U$ for every send and $V$ for every receipt. All sends there precede all receipts. Indeed every hull point other than $O$ and $C$ is on the upper chain, since $OC$ is the lower edge.

On the prefix side of Part A the single line supplies one item. Any candidate it receives can be discharged against its first subsequent mark, since it never sends afterward. That mark is later than its first exit. Outside the prefix, consecutive candidate receipts have distinct intervening marks. Keep the last receipt if no more marks are available. There are no later sends. The reserve for two departures into that line is valid since it cannot send between those departures. Neither missing lower sign is needed at a hull vertex by \S\,A.6. Thus the sorting test remains valid.

\subsection{A potential touch}

Follow the reference paths of Parts I and II. A path at the single line can enter on the last outgoing stage and leave on the first incoming one. It is strictly below this line immediately before and after that visit. It cannot return to a different starting group. Prior sign changes against the line can only be upward because all stages there are outgoing. After the visit the only possible changes are downward. Thus it would have to start and finish below the line, contrary to reversal of the two distinct groups. This transition cannot be internal on a return to this very group either. Such a path leaves above the line at its first outgoing stage and cannot get below it before the last outgoing stage.

On a return starting at this group the path leaves on its first outgoing stage and returns on the final stage from $O$. It is above its own group in between, since any downward change could not be followed by an upward change. Its join contributes zero contacts. These are exactly the signs and contact count for a central $U$ return, now with $g = 1$. Internal visits at any other single hull line on a returning path are proper. The single-change argument still holds there. The protected paths retain their deviations since none is based at a central hull point and no block was added or removed.

The deletion and nine-turn bounds of Part I therefore hold. Count the single starting name as a central $U$. The neighboring $U$ argument of Part II still works. Both putative returns exit on the first outgoing stage, both are terminal from $O$, and the path entering $i$ from $O$ has just come from the incoming position of $j = i + 1$. At an internal incoming visit on a singleton it turns at its next incoming stage. There is no line below or above the receiving line there. In particular the only remaining possible mutual swap, on a line above $V_{j}$, cannot occur at a singleton $j$. For a triple $j$ the same slope contradiction applies. Thus at least ten central $U$ names are nonisolated.

\subsection{Savings}

The line count falls by $h - e$ with unchanged primary, extra, parallel-pair loss and protected counts. Remove the separate $h - e$ central hull $V$ contributions to $N$. With $f$ as in \S\,IV.1 the necessary inequality becomes

\[
f+(14+t)/2\le 46-11h+5e-2p.
\]

This argument also allows upper reductions off the hull as in \S\,III.3 to \S\,III.4 under their conditions. A single upper hull vertex still has its retained sends before its retained receipts. Keep its $O$ stage and require a send and at least one other incoming stage there for the neighboring $U$ argument.

For $h = 5$ and $e = 3$ the right side is at most six. For $e = 4$ it is at most $11$. In that case $f \ge 4$, and if $p = 0$ then $t \ge 2$, while if $p > 0$ the right side is at most nine. All are impossible.

Write $O,B,X,Y,C$ in hull order. Let $a_{v}$ count the interior points in the ear at $v$. $X$ and $Y$ are at $3 + a_{B}$ and $31 - a_{C}$. They must both be in the end intervals in either orientation at $O$. Consequently every ear size is at most $3$ or at least $25$. Two nonadjacent ears have disjoint interiors, so at most two can be large and those must be adjacent. This does not yet exclude all small ears.

\section{A consecutive run at an end}

Here is a further reduction at $32$. At an interior point in the early part, retain only sends from a single run of outgoing slopes, with no actual slope from a smaller index strictly between two retained sends. At a late interior point use the reverse rule, keeping only receipts with no actual slope to a larger index strictly between two retained receipts. Replace the two lines there by one. Count every omitted primary. The conditions refer to all intervening slopes, not just slopes of retained pairs.

Use this rule here at one completely trimmed point $j$. Require nonempty retained activity, the ordinary end and central rules elsewhere and intact central $O$ stages. The point $j$ remains wholly trimmed after the change. Recompute the trims, using the optional addition at each other touched double, and use the first and last allowed stages for all extras. No other role changes are required.

\subsection{Binary side tests}

As a sender the single line makes its first exit a candidate unless marked. To test its later low sign suppose an earlier retained segment $ij$ with $i$ the special sender is followed by a selected segment $kl$ of greater slope at which $i$ is high. Use the first mark after that later event if a mark is the first subsequent exit of $i$. It is fresh because $i$ has no receipts and its first exit was earlier. Otherwise a further retained send from $i$ occurs after $kl$, since the line must finish low. Here and below an exit by a block is at a retained pair, whether or not ultimately selected.

Point $k$ is below $ij$ and $i$ below $kl$. The intersection of the lines is strictly between the abscissas of $k$ and $i$, since the slope of $kl$ is larger. Thus $k < i$ and

\[
m_{ij}<m_{ki}<m_{kl}.
\]

The incoming slope at $i$ is between two retained sends, a contradiction. This uses only earlier high signs of senders. It also works before the other lower signs have been established.

For a late single receiver use the $r - 1$ unreserved marks between $r$ candidate receipts and keep the last receipt if no more marks are available. Its high sign persists. If it was high at a selected earlier event, some candidate receipt must have preceded that event. Otherwise the first fall after the event and before the first receipt would be an extra unreserved mark. Such a fall cannot be reserved since the noncandidate receipt before the reserve requires a low line first.

Write $ab$ for the earlier chosen pair and $cj$ for the last receipt. Then $j$ is below $ab$ at the alleged failure and $b$ is below $cj$ by the later high sign of $b$. The line intersection has abscissa strictly between those of $j$ and $b$, in that order. Therefore $b > j$ and

\[
m_{ab}<m_{jb}<m_{cj}.
\]

This lies between the earlier candidate receipt of $j$ and its last one, contradicting the run condition. For a single late reduction there is no dependence on the low signs of senders or on other low receiver signs. All other charges of Part A apply. In particular if the single receiver is in the prefix it can never send, so receipts use fresh later marks. A single early line outside the prefix has no receipts.

\subsection{Protected names and returning paths}

With just one such deletion of a line at an interior end point, omissions of primary pairs there cannot make a central nonhull triple extreme. All original hull points are still among its partners. Nor can they make a last extra sender and a first extra receiver coincide. All other points except possibly the deleted partner would have to be below the line, by the same coverage of indices as in Part A. An omitted interior point cannot be the only one above such a line. Always check the existence of the touched end roles and keep the $O$ stages needed by the neighboring $U$ argument.

On a returning path not starting at the new singleton, there can be at most one visit to it. All such visits change sign in one direction, and a change back would need a slope of the opposite kind strictly between two retained stages there. Thus if its number $u$ of changes is at least three, its weight $u - 1$ covers twice the number of visits. The remaining visit, passage and deletion counts in Part I hold as before. At omitted pairs use the passage test of \S\,III.2 in the neighboring $U$ argument of \S\,III.4. No returning name counted in $N$ starts at this completely trimmed singleton.

\subsection{Count for six positions at each end}

In the application with all hull vertices in the ends, $t,p$ are counted after the reduction. There are still $4 + t$ whole end groups. The new singleton is not protected, so $D = 32 - h - 1 - t$. Relative to the formula in \S\,III.1 the count saves eight units of trim contribution for the one removed line, loses two units from $D$ and loses $d$ omitted primaries. In explicit form

\[
f+(14+t)/2+6-d\le 46-6h-2p.
\]

The right side includes the new $p$. The coefficient of a single removed line is eight.

\section{Pentagons with empty ears}

A 32-point avoider cannot have a pentagonal hull with no point strictly inside any ear. The proof uses only the finite restrictions in \S\,III.3 to \S\,IV.3. Here an ear is the open triangle of a hull vertex with its neighbors.

\subsection{Extremes seen from all five vertices}

Write $O,B,X,Y,C$ in hull order. For each choice of $O$ the other hull vertices are at $2,3,31,32$ and the $27$ interior points at $4$ through $30$. The usual ends give $t = 1$, $p = 1$ and $f \ge 5$ in \S\,IV.1. Thus the left side of \S\,III.4 without reductions is at least $12.5$ against $14$.

Let $q$ be the last interior point in this order, at $30$. The line $Oq$ has just $Y$ and $C$ on its short side. Turn it slightly about $q$ to leave just those two points on that side and to avoid all other points. We claim that in the radial order at every hull vertex $q$ is among the first three or last three interior points.

Otherwise use that vertex as anchor for a new projection. If the anchor is not $Y$ or $C$ the two excluded vertices are above the transformed line. If it is $Y$ or $C$ they are below it. This follows because the anchor goes arbitrarily far below the other points while the line, which avoids the anchor, has bounded height over the projected set. Equivalently, the transformed line has a finite limiting graph and the projection has positive denominator on the set.

In the upper case omit the two pairs to $Y$ and $C$ and make $q$ upper. Only hull endpoints lose those pairs and the $O$ stage in the new projection is kept. The gain is $4.5 - 2 = 2.5$. In the lower case order the two neighbors so the other excluded vertex is second. Now both deleted pairs are incoming at $q$. The last send is unchanged. The lower gain is $4 - 2 = 2$. No required extra at another interior point changes. Both gains exceed $1.5$.

If the chosen orientation puts $q$ at $27$ instead of a central index, shorten the late end to five. Interior ranks $4$ through $24$ correspond to indices $7$ through $27$, so this covers the entire claimed exception. The line count increases by one, the primaries by five and ordinary extras by three. Trims and protected count before reduction are unchanged. The whole end contribution falls by one, and ten forced $U$ names remain in the $21$ central places. Hence the available margin rises by just $0.5$ to two. This suffices in the upper case. In the lower case $q$ forces its own $U$ at the last central position, with ten more among the preceding twenty. This recovers the half-unit. The five exterior gates from the original calculation are still available, as the relevant within-end and $O$ contacts are unchanged. The contradiction proves the claim.

\subsection{A run in the original projection}

Return to $q$ at $30$. Its only larger indices are $Y,C$. Put $s = m(q,C)$, $t' = m(q,Y)$, where $m$ denotes ordinary slope. As $Y$ is on the upper hull, $s < t'$. The other $26$ interiors are all to the left of $q$. Of their slopes to $q$ at most two are on one side of $s$, by the claim at $C$. Indeed the two sets are the two sides of the ray $Cq$ among those points. Likewise at most two are on one side of $t'$, by the claim at $Y$.

Consequently one of the three intervals cut out by $s$ and $t'$ contains at least $22$ of these $26$ slopes. If it is an outside interval at most two are missed. If it is the middle interval at most four are missed. The hull slope $m(B,q)$ belongs to that middle interval. Point $q$ is above $BC$ and below $BY$, since the ears at $O$ and $X$ contain no point, respectively. This gives $s < m(B,q) < t'$.

Keep exactly the previously permitted receipts at $q$ in that interval. There are many such receipts even after excluding the three other late interior indices. Among the non-$O$ primaries omitted at $q$ there are at most five. In the outside case count two interiors and both $B,X$. In the middle case count four interiors and $X$. Let $\delta$ be one if the $Oq$ primary is omitted and zero otherwise. The total $d$ is at most $5 + \delta$.

\subsection{The last count}

Use \S\,IV.3 with this single late line. The left trim contains $O,B,X$ and half of group $4$. The right trim contains $C,Y,q$ and half of group $29$. Thus $t = 0$ and $p = 2$. The required end roles exist, since only pairs to the single interior point $q$ were omitted. All central $O$ stages remain. The first and last extras cannot collide by the hull argument in \S\,IV.3.

The five earlier safe gates are $OB$, $OX$, the bottom encounter of $O$ with group $4$, $BX$ and $YC$. Add $Oq$ when omitted, since only the singletons $Y,C$ lie on its short side. Then $f \ge 5 + \delta$. The inequality of \S\,IV.3 requires

\[
(5+\delta)+7+6-(5+\delta)\le 46-30-4.
\]

This says $13 \le 12$ and proves the exclusion. All orientation tests apply to the original real set, with small generic changes only to order disjoint stages. The remaining pentagon case has at least one nonempty ear subject to \S\,IV.2.

\section{Pentagons with an occupied ear}

If a real 32-point set with no three collinear has no crossing family of size five, its convex hull is a triangle or a quadrilateral. The earlier exclusions are in \S\,III.1, \S\,IV.1, \S\,IV.2 and \S\,IV.4. Here are the remaining pentagon cases.

Write $O,B,X,Y,C$ in order and let $a$ and $b$ be the numbers in the ears at $B$ and $C$. By \S\,IV.2 all five hull vertices are in the ends and every ear is small $(0$ through $3)$ or large $(25$ through $27)$. The count before any reductions requires

\[
f+(14+t)/2\le 16-2p.
\]

Use the exterior gates in \S\,IV.1, giving at least five and a sixth when $31$ is double.

\subsection{Small ears at the two neighbors of \texorpdfstring{$O$}{O}}

Suppose $a,b$ are both small. Then $X$ is at $3 + a$ and $Y$ at $31 - b$. Whenever $a$ is positive take the last edge $wX$ on the chain from $O$ to $X$ exposed on deleting $B$. Its endpoint $w$ is strictly between $B$ and $X$ in the radial order, so $wX$ is within the early part. Only $B$ is above it in the primal. Both singleton-to-double encounters are unblocked at exterior ranks and at least one avoids the possible protected path at $w$. This supplies at least one more gate.

Similarly for $b$ positive take the first edge $Yw'$ exposed on the chain from $Y$ to $O$ on deleting $C$. It is within the late part and supplies at least one more gate. If $b = 1$ then $w'$ is $31$, fully trimmed, so it supplies two. These are different from the first gates and from the gates of \S\,IV.1. No $O$ edge is included in these additions.

If just one of $a,b$ is positive, orient to take $a = 0$. The left trim is partial at $4$. The right contains a full double at $31$. Thus $t = 1$ and $p \ge 1$. The left side is at least $7 + 15/2$ against at most $14$. If both are positive, $t = 2$. For $b \ge 2$ the right trim is partial and already $6 + 8$ is the entire budget before the new gates. For $b = 1$ the left side is at least $6 + 1 + 2 + 8$ against $16$. This proves that any two small ears at vertices distance two apart are both empty.

\subsection{Large ears}

There can be at most two large ears, necessarily adjacent, by disjointness of nonadjacent ears. If two occur, take $O$ and $C$ to be their vertices. The ear at $B$ is empty because it has a small ear at distance two. Thus $X$ is at $3$ and $Y$ is at $4$, $5$ or $6$. The right trim has one complete double and a partial double. The left has no complete double. With $t = 1$ and $p \ge 1$ the left side is at least $6 + 1 + 15/2$ against at most $14$. The additional one comes from deleting $O$ as in \S\,IV.1.

If there is just one large ear, choose its vertex as $O$. Both adjacent ears are empty by the distance-two rule. We have $t = 1$, $p = 1$ and the initial five exterior gates. There is just $1.5$ left in the count.

The chain exposed on deleting $O$ gives at least two further top encounters if it has two or more intermediate vertices. With one such vertex $w$, the following cases suffice. If central, take the top encounter at $Bw$ and the $V$ encounter at $wC$. Only $O$ is above in the dual, so both have exterior ranks. At $wC$ the first receipt into $w$ has occurred, since there are earlier points above that supporting line other than $O$. Its last send is later because other available partners lie above the line. Thus the protected path is on $G$.

If $w$ is at $4$, reverse the order after $O$ so it is at $30$. The two neighboring ears remain empty. At $30$ it is fully trimmed and has its extra receipt earlier than $Bw$, so the encounter of $B$ with its $G$ and both encounters at $wC$ are available. In the other end cases $w$ is whole. Give it the optional addition as allowed in Part I. At an early $w$ take both contacts with $B$ and the $G$ contact with $C$, since its last send comes later. At a late $w$ take both contacts with $C$ and the $G$ contact with $B$, since its first receipt comes earlier. None touches a protected path. The optional addition lowers $D$ by one but adds one block and one forced nonisolated end name, costing only half a unit net. Three extra gates suffice even with this cost.

Therefore no ear can be large. If all ears are small, all are empty by the distance-two rule, contrary to \S\,IV.4. This excludes five hull vertices.

\parthead{V}{The triangle and the quadrilateral}

\section{Two interior singletons}

For a triangular hull in the projection of Part A, keep every usual primary block, but give the early point $P$ at position $3$ and the late point $Q$ at $31$ just one line each. They retain only their early sending and late receiving roles respectively. This time there is no need to omit a pair to obtain the run condition of \S\,IV.3.

With six positions at each end $P$ is always in the binary prefix and $Q$ outside. Neither has extras. Use ordinary additions at the triples and touched doubles. The essential issue is that an early sender might be on the wrong side after departing, and a late receiver might be on the wrong side before receiving. The following are two choices made at different steps of Part A.

\subsection{Which departure to use}

If $P$ first exits by a mark, discharge its item. Otherwise if it last exits by a mark, use that mark. $P$ has no receipts or reserves. In the remaining case let $c$ and $d$ be its first and last blocked departures. $P$ is high up to $c$ and low after $d$. The hull point $B$ has at most one candidate, on its own first exit. This stage is known before treating any transfers. Even if the candidate later disappears, keep this stage for the following test.

Use $c$ unless the $B$ candidate stage lies strictly between $c$ and $d$ and $P$ is high there. In that exception use $d$. No other departure from $P$ is a candidate. Apply the usual transfer and receipt rules. If the $P$ item transfers to a different sender its original segment is no longer needed. All other senders obey the ordinary rules. In testing earlier high or later low signs at a nonincident selected event, the proof for an ordinary sender uses no signs of $P$ or $Q$. In particular an ordinary nonhull sender with a later low-sign failure can be discarded as in \S\,A.5.

Suppose $P$ survives with $c$. If $P$ is high at a later selected pair $kl$, then $k$ is below the line of $c$, and $P$ is below $kl$. The increasing slopes place the intersection strictly between the abscissas of $k$ and $P$, in that order. Hence $k < P$. The $O$ stages are later than $d$. This leaves only $B$ between $c$ and $d$, excluded by the choice.

Suppose $P$ survives with $d$ and is low at an earlier selected $kl$. That event is between $c$ and $d$ and cannot be from $O$ or $B$. Thus $k > P$ and $k$ is an ordinary nonhull sender, since the only remaining hull point $C$ is not a sender. Point $k$ lies above the line of $d$ by its low sign there. But $P$ lies above $kl$, so the larger slope at $d$ places the intersection to the left of $P$, and $k$ above the line of $d$ places it to the right of $k$. This contradicts $k > P$. The later low sign for $d$ holds by its definition. Hence both sender tests hold.

\subsection{Which receipt to use}

First settle the ordinary receipt lists including $C$, so that at most one provisional segment to $C$ is kept. At $Q$, with $r > 0$ candidates, use the usual $r - 1$ gap marks or discharge all $r$ if enough marks exist. Without a spare mark, $Q$ is low at every earlier selected event before the first receipt and high after the last. A first fall after an offending high event before the first receipt would be unreserved, as would a fall after the last. Write $u$ and $v$ for the first and last candidate receipts.

Keep $v$ unless the provisional $C$ segment occurs strictly between $u$ and $v$ and $Q$ is high there. In that exception keep $u$. The $r - 1$ marks pay for all the other receipts regardless of the choice. $G$ and $U$ candidates of the same ordinary sending group can coexist only at the very same stage and with the same target. No other retained segment thus shares a sender with the chosen receipt. Subsequent sender discharges may still remove segments.

If $v$ survives and $Q$ is high at an earlier retained $ab$, then $Q$ is below $ab$ and $b$ below the line of $v$. The intersection lies strictly between $Q$ and $b$ in that order, so $b > Q$. This can only be $C$, contrary to the choice. If $u$ survives and $Q$ is low at a later retained $ab$, the stage lies between $u$ and $v$ and is not the provisional $C$ stage. Hence $b < Q$. It is an ordinary nonhull receiver and lies above the line of $u$ by its low sign there. Point $Q$ lies above $ab$, so the intersection lies to the right of $Q$ and to the left of $b$, a contradiction. This proves both receiver signs.

The two choices are compatible even for a candidate $P$ to $Q$. The departure choice uses only $B$'s unique possible first exit. The receipt choice uses only the provisional choice at $C$. The contradictions in the two tests use respectively the sender signs of other groups and the receiver signs of other groups, without requiring the other special point's unproved sign. The genuine hull endpoints use the final triangle test in \S\,A.6. Thus five segments would follow from a failed binary sort.

\subsection{Counting the exceptional returns}

For $P$ only one smaller index other than $O$ can interrupt two outgoing visits, namely $B$. The $O$ stages are too late. For $Q$ only $C$ can interrupt two incoming visits. On any returning path from a whole group, if $P$ is visited at least twice then the path must have followed the line of $B$ straight through $BP$. The corresponding statement at $Q$ uses $C$ through $QC$. Since $B$ and $C$ are singletons, at most one reference name can use $B$ in this way and at most one can use $C$. Exempt those names from $N$. If a gate was set aside at that stage, a component of retained identities never uses it, so no such return occurs there.

All other relevant returns have at most one visit at either of the new singletons, hence the weight bound of \S\,IV.3 holds. The neighboring $U$ proof still works on pairs of unexempted names. In ten disjoint central pairs plus one required name per whole end group, lose at most one count per exempted name. In a component with one other name which is exempt, use only the ordinary $2s$ bound. The stronger estimate is needed only if that name was counted.

Now $L = 79$, $t = p = 1$, $r = 2$, $D = 26$ and $N \ge 10 + 5 - 2 = 13$. The partial group is $4$ and the completely trimmed double is $30$. The primaries are $466$ and extras $62$. The count requires

\[
466+62+2+2(26)+f+N/2\le 8(79)-36,\qquad f+N/2\le14.
\]

$OB$, $OP$ and the $G$ encounter at $O4$ give $f \ge 3$. Further choices of $f$ and reductions can now be tested against a remaining margin of only $4.5$. In particular for further valid upper and lower reductions at central points add $4.5x + 4y - d$ to the left, provided the added omissions preserve the slope and special-stage arguments.

\section{Ordered receipts and the second ray}

In addition to \S\,V.1 give $T$ at index $30$ a single receiving line. The other two late singletons are $Q = 31$ and $C = 32$. Keep a nonempty subset of the usual incoming primaries at $T$ so that at most one of $m(T,Q)$ and $m(T,C)$ is strictly between the first and last retained slopes there. The corresponding blocks are omitted only at $T$. The other singletons use their usual pairs. This allows one intervening slope beyond \S\,IV.3.

\subsection{Choosing receipts}

After the prefix charges and transfers, take the three receiving lists in decreasing order of index, $C$ first. At any of them discard all $r$ receipts if enough marks are available. Otherwise the only available marks are $r - 1$ gaps as in \S\,V.1. We may keep any one of those receipts. At a single receiving line no optional extra applies. Its boundary status is low before the first and high after the last at every nonincident selected event.

At $C$ keep the last receipt when one is needed. At each subsequent point $j$ prescribe that its retained receipt precede every already chosen event at which $j$ is high, and follow every already chosen event at which $j$ is low. At $Q$ there is at most one earlier choice to respect, namely the receipt at $C$ if one was retained. At $T$ an obstruction would need an earlier chosen event $u$ with $T$ high followed by a later one $v$ with $T$ low. This order of statuses would require the receipt to precede $u$ and follow $v$.

In every other case the choice exists. In particular if $j$ is low at an earlier event and high at a later one, a candidate receipt must occur between them. A rise without one would require a further unreserved fall before the next receipt, in addition to the gap mark already needed to reach the earlier low status. If there is no later receipt, a fall before the earlier low status following the last receipt would itself be extra. This reasoning also handles an interval before the first candidate. A first fall after a nonincident high event is unreserved because the receipt beginning a reserve must find the line low.

The prescriptions give both signs between selected single receivers. If a smaller-index receiver $j$ is high at a later stage to a larger-index receiver $k$, the later supporting line is above the earlier one at $j$ and increases faster, hence also lies above it at $k$. Thus $k$ is low at the earlier stage. Likewise if $j$ is low at an earlier stage to $k$, then $k$ is high at $j$'s later stage. These implications concern the receiver lines and hold before any subsequent sender discard.

In the obstructing order at $T$, the two chosen receiver endpoints to the right of $T$ lie on opposite sides of the other's supporting line with precisely these signs. At $T$ the earlier line $u$ lies above $T$ and the later line $v$ below $T$. Therefore the slopes from $T$ to both receivers lie strictly between the slopes of $u$ and $v$. For the endpoint on $u$ use that it lies below $v$. For the endpoint on $v$ use that it lies above $u$. The first candidate at $T$ precedes $u$ and the last follows $v$. This contradicts the one-intervening-slope condition.

An ordinary nonhull receiver to the left already has both required signs at the other selected events. The same increasing-slope implication then gives the signs of any larger-index single receiver at that ordinary event. An extreme receiver is needed here only at $C$, which was included in the prescriptions. The early choice of \S\,V.1 depends only on the first exit at $B$ and is unchanged. Thus the binary proof still works.

\subsection{Accounting}

The left trim is $O,B,P$ and half of $4$. The right is $C,Q,T$ and half of $29$. Here $P$ is index $3$. Thus $L = 78$, $t = 0$, $p = 2$, $D = 26$, $M = 62$ and $r = 2$. A new first or last at a group paired with $T$ still satisfies the rules, since $T$ is interior and its omission cannot leave a nonhull point exposed or a line supporting all hull points without being a hull edge. The other touched doubles have many remaining partners. There is no change to central $O$ stages.

In the count of \S\,V.1 allow one further exceptional name for two visits to $T$. They must be separated by a passage through $T$ on the single line of the unique possible intervening partner $Q$ or $C$. The other earlier exemptions at $P$ and $Q$ still cost at most two names. The ten central pairs and four whole ends therefore yield $N \ge 11$. The same omission and visit arguments as in \S\,III.4 apply, with the singletons as in \S\,V.1.

Write $d$ for the number of omitted primaries at $T$ other than $OT$. If $OT$ is omitted, exactly cancel this omission in the inequality by setting aside its unblocked gate at ranks $3$ and $4$, since only $C,Q$ are on the short side. Let $F$ count safe exterior encounters beyond $OB$, $OP$ and the bottom encounter at $O4$ and beyond this possible $OT$ gate. Then

\[
3+F+11/2\le 8(78)-36-466-62-2-2(26)+d=6+d.
\]

The chain exposed by deleting $O$ always provides $F \ge 1$. It has at least two edges and only the transition to the late part can block a top encounter. An omitted pair can only remove a primary. Partial point $4$ is still before its last send at the top encounter. The first receipt at $29$ is earlier by the same support argument in \S\,IV.1. Thus $d \ge 4$.

\subsection{Consequence in the radial order}

For either of the two lines $TC,TQ$ take the retained incoming stages on just one side in slope order. The other line can contribute at most one intervening slope. Hence among allowable senders $2$ through $26$ at least four must be on each side of each of these two lines. Otherwise keep the larger side and obtain $d \le 3$. For points left of $T$, comparisons with $m(T,C)$ or $m(T,Q)$ are precisely the strict line-side tests.

The point $T$ is the second interior point from the $C$ end in $O$'s order. In $C$'s order it has at least three interior points on the $B$ side and at least four on the $O$ side. Indeed $B$ is above $TC$, $O$ below, and at most one of the counted senders on the $B$ side is a hull point. This holds for every ordered triangle.

\section{A reduction at depth two}

Continue the triangle argument in \S\,V.1 to \S\,V.2. Return to the projection with just the two interior singletons $P,Q$ as in \S\,V.1. The count has margin $4.5$ beyond the three gates $OB$, $OP$ and the bottom encounter at $O4$. We show that for every oriented triangle a central reduction worth two is available, and that a point immediately exposed at the anchor cannot be central. The permitted one-place change of the end intervals is specified below.

\subsection{A point to use in the new view}

Take any $O,B,C$. From $C$, take the second interior ray from the $O$ end and let it contain $z$. Denote the first such point by $w$. By \S\,V.2 applied with source $C$ and target $O$, the radial order at $O$ has at least three interiors on the $B$ side of $z$ and at least four on the $C$ side. Thus $z$ is at position $6$ through $27$. The line $Cz$ cuts off just $O,w$. Turn it slightly about $z$ to put $C$ on the other side with all remaining points. In the $O$ projection the two points below this line are precisely $O,w$. This is because the projection preserves the separation and puts $O$ arbitrarily far below the line avoiding it.

Use six early and six late positions, except that for $z$ at $6$ use five early, and for $z$ at $27$ use five late. Decreasing one end size by one raises $L$ by one, adds five primaries and three extras and removes one whole end contribution to $N$. The first three changes cancel. The central interval has odd length $21$ in this adjustment. A lower reduction at its new endpoint forces $U$ there by \S\,III.4. Use ten neighboring pairs in the other twenty places. This restores the lost whole end contribution. The two possible exemptions in \S\,V.1 still cost at most two names. Hence there is no net loss in the $4.5$ margin when the point moved in from the end is reduced as a lower point.

\subsection{The first exposed chain}

Let $W$ be the intermediate vertices on the lower chain between $B$ and $C$ after removing $O$. This set is nonempty since the triangle contains interior points. A point $v$ of $W$ has a strict supporting line with just $O$ below. It cannot be central in the original projection or at position $6$ or $27$. Otherwise make the appropriate adjustment for $v$ alone, omit just $Ov$ and make the lower reduction at $v$. The gain is $4 - 1 = 3$.

Two further safe gates suffice for a contradiction. If there are two or more intermediate vertices, take unblocked top encounters on the exposed chain. There is at most one blocked top encounter, into the late part, and the protected-path checks in \S\,IV.1 apply. At $v$, $U$ is still the top line, and neither of its two positions is protected. If $v$ is the only intermediate vertex, use the top encounter on $Bv$ and the $V$ encounter on $vC$. The latter is unblocked because $vC$ has the least outgoing slope and there are other sends. This gives $3 + 2 > 4.5$.

This argument at $6$ or $27$ gives the further exclusion of $28$ by reversing the order, since $34 - 28 = 6$. It follows that $W$ lies wholly in positions $3,4,5,29,30,31$ in either order. The first point of $W$ cannot be at $4$. It is the first interior ray from $B$ toward $O$, whereas index $4$ would make it the second from $O$ toward $B$. That is impossible by \S\,V.2 applied to that second ray. Similarly the last cannot be at $30$. These are statements about the two endpoints of $W$, which may coincide.

\subsection{The depth-two point}

The point $w$ used in \S\,V.3.1 is the endpoint of $W$ nearest $C$. Since $z$ is outside $W$, make the lower reduction at $z$ by omitting $Oz$ and $wz$. All other slopes at $z$ are on the required sides, and the gain is $4 - 2 = 2$. In particular omitting a point below the chosen line cannot remove the greatest outgoing slope when there are retained outgoing partners. The deleted partners are $C$'s first ray $w$ and the anchor, and $C$ itself is retained.

If $w$ is an end double with an addition, recompute its relevant first or last. This does not produce a double extra. At an alleged collision every third point would be below the pair except possibly an omitted partner, and in these omissions only the partner at $z$ loses the anchor. For the reduced $z$ its omitted $O$ lies below its last outgoing line, since the slope from $O$ is greater. Every other potential exception is interior. All hull points are therefore below or on the pair, impossible at a nonhull endpoint. All necessary end placements have many retained partners. The lower reduction itself has no protected position. The two omissions do not remove a stage needed by a returning pair of adjacent $U$ names since $z$ cannot supply an isolated $U$.

The early and late singleton choices in \S\,V.1 still work. The only anchor anomaly for $P$ lies beyond its sends and the only other smaller index is $B$. For $Q$ only $C$ is larger. The transfer rules at a lower point are precisely those of \S\,III.3, with the sign test as clarified in \S\,III.4. The two possible repeated-visit exemptions are unchanged.

Thus beyond the depth-two gain there can be at most $2.5$ further units from safe contacts, saved exemptions and any optional changes. The next step is to count these on $W$.

\section{Excluding the triangle}

Every triangular-hull set of $32$ real points in general position forces five segments crossing pairwise in both relative interiors.

Use \S\,V.1, \S\,V.2 and \S\,V.3. In each orientation we have the lower reduction at $z$ and the two necessary omissions there, worth two. After $OB$, $OP$ and the bottom encounter of $O$ with group $4$, only $2.5$ further units can fit. Recall that $W$ consists of the intermediate vertices exposed between $B$ and $C$ after deleting $O$. All its positions are in $3,4,5,29,30,31$. Its first cannot be $4$ and its last cannot be $30$. This is unchanged by the one-place adjustment for $z$.

\subsection{Counting on W}

Every edge on this chain has just $O$ on the lower side. Its top-to-top encounter has ranks $2$ and $3$ and is safe unless it is the transition into the late part, as in \S\,IV.1. At an optional whole end point we can also use the other line at a within-end edge when the other endpoint is a singleton. Both ranks are exterior and the optional addition makes neither name protected. The optional addition costs $0.5$ net, since it adds a block and a nonisolated name and removes one protected name. For a fully trimmed double the addition is already included and neither name is protected.

When $BP$ is a chain edge, set aside its within-early encounter. The repeated-visit exemption for $P$ in \S\,V.1 can be dropped. Such a repetition requires following the line of $B$ straight through $P$ at that very stage. No relevant returning path can do so, since an isolated retained name and any component with a sole unprotected whole name have only retained identities. We recover $0.5$ in addition to the gate. The same argument applies to $QC$.

If $W$ has at least three vertices there are at least three safe top encounters, already too many. If it has two and they are in opposite ends, the first is $3$ or $5$ and the last $29$ or $31$. At $3$ and $31$ count the adjacent gate and the saved exemption. At $5$ or $29$ use the optional addition to get both encounters with $B$ or $C$, paying $0.5$. Each end contributes at least $1.5$.

If both lie at the same end, orient that end late and use the reduction of \S\,V.3 for this orientation. The last vertex is then $31$, since $30$ is excluded and two vertices must fit. The preceding one is $29$ or $30$. At $QC$ gain $1.5$, and on the preceding within-late edge take both encounters, paying at most $0.5$ if the whole double at $29$ is used. Again the total is at least three. The extra optional stages have no conflicts by the support test in \S\,V.3. No new contact here is one of the three base gates.

\subsection{A single exposed vertex}

If the only exposed point $w$ is at $5$ or $29$, orient it at $5$. The end still includes $5$ in the adjusted sweep. Use its two existing lines as a lower point under \S\,III.3. Add the incoming primaries from $B$, $P$ and $4$. There is none from $O$. The supporting line at $w$ after removing $O$ makes all these receipts earlier than its existing retained sends. Keep the extra $V$ sender at the last of those sends. The pair $wz$ omitted at $z$ is still omitted. All other end roles remain available, and at a putative conflict only omitted interior partners could violate the supporting condition, since $O$ is below the last outgoing line. Thus the addition is legitimate.

The lower reduction proof of \S\,III.4 is local at this double. In particular its $U$ cannot return, so it still gives the required one whole end name. The extra at the last send would be terminal for the path using its detour. A returning $V$ leaves at the first receipt and enters on the last send, with zero endpoint contribution. The repetition bound for an ordered double is unchanged. The neighboring central proof only uses the central starts and the roles actually occupied, so the new incoming position at $5$ does not remove an adjacent-pair charge. The early exception at $P$ still has only $B$ and the later anchor stages on its smaller-index side.

This costs no new physical line. The three new primaries and one new extra, less two from the former stationary protected name, give a gain of two. Take the top contact at $Bw$ and the $V$ contact at $wC$ as well. The first is above the receiving $V$. The second is unblocked, since $wC$ is the least outgoing slope and there are many other retained sends. This exceeds the remaining $2.5$ units.

Therefore at every hull vertex $O$ there would be a unique exposed $w$, and it would be at $3$ or $31$. Orient at $3$. From $O$ it is the first interior ray toward $B$. Hence it is exposed at $B$ too, by the edge from $O$ replacing $OB$ after removal of $B$. By uniqueness it is the only new vertex at both deletions. Viewed from $C$ it must then be the first interior ray toward $O$ and also the first toward $B$. These are the two opposite ends of a list of $29$ distinct rays. This excludes a triangular hull.

Only proper side tests have been used. The proof allows coincident interior crossing locations.

\section{Excluding the quadrilateral}

A real 32-point set in general position avoiding a crossing family of size five cannot have a quadrilateral hull. This argument uses the one-line rules of \S\,IV.2, \S\,V.1 and \S\,V.2 and the lower reduction of \S\,III.3 to \S\,III.4.

\subsection{The fourth vertex has to be at 3 or 31}

In the anchored order let the hull be $O,B,X,C$. If $X$ is not at $3$ or $31$, orient so it is either central or at $4$, $5$ or $6$. The reversal maps index $i$ to $34 - i$. Use the interior singletons $P = 3$, $Q = 31$ of \S\,V.1. Use one line at $X$, including in the central case by \S\,IV.2.

The choices for $P$ and $Q$ still work. In the proof for $P$ the only additional possible sender lacking a lower sign is $X$. If $X$ is a sender and $P$ has a selected segment, the receiving endpoint of that segment is to the right of $X$ since the senders lie in a prefix. Thus $X$ is strictly above its supporting line, being an upper hull vertex. This is exactly the low sign in the proof for the last $P$ departure. In the proof for $Q$, if $X$ is another receiver it lies strictly between the sender to $Q$ and $Q$. Again $X$ lies strictly above that line, the needed low sign at the first $Q$ receipt. The high signs at $X$ are unchanged.

The count uses $N \ge 14 + t - 2$, allowing both singleton exceptions. For central $X$, $L = 77$, $D = 25$, $M = 59$ and $r = 2$, so the residual budget for $f + N/2$ is $8(77) - 36 - 466 - 59 - 2 - 50 = 3$. This is impossible. For $X$ at $4$, $5$ or $6$, $L = 78$, $D = 25$ and $t = 1$. The extra and trim counts are at least $M = 61$ and $r = 1$. Thus the budget is at most ten, whereas $f \ge 4$ from $OB$, $OP$, the bottom $O4$ encounter and $BX$, giving at least $4 + 13/2$. This proves the assertion.

The index of $X$ is $3$ plus the ear count at $B$. Each ear therefore has either zero points or all $28$ interior points. Opposite ears partition the interiors. Name the quadrilateral $A,B,C,D$ cyclically with $A$ and $B$ the two adjacent full ears. Use the orders based at $A$ toward $B$, at $B$ toward $A$, at $C$ toward $B$ and at $D$ toward $A$. In each case the opposite hull vertex is at $31$.

\subsection{A rank restriction}

Use any of these orders, denoting its hull by $O,H,X,J$ with $H$ second, $X$ at $31$ and $J$ last. Use $P$ at $3$ as an interior singleton. Give the final interior $T$ at $30$ a single line by the one-intervening-slope rule of \S\,V.2. The three rightmost recipients are $T,X,J$. $X$ can be handled by the choices there exactly as a singleton receiver. It needs no exemption for repeated visits, since it is on the upper hull. The remaining two exemptions are at $P$ and $T$.

In the notation of \S\,V.2 the trims, line count, extras and protected count are identical, but $N \ge 12$. Four unconditional safe gates are $OH$, $OP$, the bottom $O4$ encounter and $XJ$. Omission of $OT$ is again canceled by its own exterior gate. Hence $4 + 12/2 \le 6 + d$, so $d \ge 4$. As in \S\,V.2.3, each of $TX,TJ$ has at least four allowable senders from indices $2$ through $26$ on each side.

Apply this from $C$ toward $B$. Let $z$ be its $T$. The line $Cz$ has only $A,D$ on its short side. In the $A$ order toward $B$, at least three interior points lie on the $B$ side of $Az$ and at least four on the $D$ side. Indeed the four senders on the $B$ side can include $B$ and the four on the other side are all interior. Hence $z$ has index $6$ through $26$ in that order.

\subsection{What happens at each full ear}

At $A$ use the one interior singleton $P$ at $3$ and the hull singleton $C$ at $31$, leaving $30$ a double. Before further changes, $L = 79$, $D = 26$, $M = 62$, $r = 2$, and $t = p = 1$. Thus $f + N/2 \le 14$ with $N \ge 14$ after the one possible $P$ exemption. There are four base gates as in \S\,V.5.2. The margin is three.

Tilt $Cz$ through $z$ to leave just $A,D$ on its short side, excluding $C$. These two are below in the $A$ projection. Reduce $z$ as a lower point omitting the two pairs to $A,D$. Its greatest outgoing partner is not lost since the omitted right partner lies below the supporting line and there are many others. The omissions affect no extras at the two hull endpoints. The gain is two. If $z$ is at $6$, shorten the early part to five. As in \S\,V.3, the line and block changes cancel, and the forced $U$ at the new endpoint restores the half-unit from one fewer whole end. Thus just one further unit is possible.

There is a nonempty lower replacement chain between $B$ and $D$ after deleting $A$. It can have only one intermediate point $w$. Two or more would give at least two safe top encounters. If $w$ is central, use the top encounter at $Bw$ and $V$ at $wD$ as in \S\,IV.5. This is also valid for $w = z$. If $w$ is at $30$ it is fully trimmed and both encounters with $D$ are unblocked within the late part. A whole end $w$ supplies both encounters on its within-end edge on taking the optional addition, costing only $0.5$. If $w$ is $P$, set aside $BP$. This removes the only possible exemption as in \S\,V.4, gaining $1.5$. The only remaining location is $4$, the early partial group.

Thus deleting $A$ exposes just $w$ at $4$, and the same argument interchanging $A,B$ and $C,D$ proves that deleting $B$ exposes just one point at $4$ in the order from $B$ toward $A$.

\subsection{The boundary contact}

In the order from $A$ the first interior point $P$ toward $B$ is precisely the point exposed by deleting $B$, since the replacement chain begins at $A$ and has just that one intermediate vertex. In the order from $B$ the first interior point toward $A$ is $w$, and the second is $P$. Consequently only $A$ and $w$ lie on the $A$ side of $BP$. In the $A$ projection at the stage $BP$ the only lines higher than the two singleton lines are $A$'s line and the two lines of $w$. Thus the gate has ranks $4$ and $5$.

No returning path in an isolated retained component or a component with just one unprotected whole name can follow $B$ straight through $P$ there. Both before and after the gate its component would have to be wholly retained, which excludes rank $4$. This removes the $P$ exemption without setting aside any boundary gate. The chain already supplies one safe gate, the top encounter on $Bw$. The extra half-unit contradicts the remaining margin of one. This excludes the quadrilateral. Together with the previous sections this eliminates every possible convex hull of an avoiding set and proves the theorem.

\roles
\end{document}